\documentclass[a4paper,11pt]{article}
\usepackage[top=24mm,bottom=26mm,left=23mm,right=23mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\newcommand{\entry}[3]{\par\begingroup\leftskip=#1em\noindent\llap{#2\enspace}#3\par\endgroup}
\newcommand{\follow}[2]{\par\begingroup\leftskip=#1em\noindent#2\par\endgroup}
\newcommand{\Needspace}[1]{\par\penalty-125\vskip0pt plus #1\penalty-100\vskip0pt plus -#1\relax\penalty9999}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,57,81}
\definecolor{linkink}{RGB}{20,85,118}
\usepackage[unicode,colorlinks=true,urlcolor=linkink,citecolor=linkink,linkcolor=ink]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Nontrivial common zeros of a quadratic and a cubic form in at least fourteen variables over certain p-adic fields},pdfsubject={The Artin-type conjecture for a quadratic and a cubic form over p-adic fields of residue characteristic at least 5 and residue field size at least 7}}
\newcommand{\Heading}[1]{\Needspace{6\baselineskip}\section*{\color{ink}#1}}
\newcommand{\Subheading}[1]{\Needspace{8\baselineskip}\subsection*{#1}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\newcommand{\manuscriptstatus}{Research manuscript}

\begin{document}

\fontsize{10.95pt}{14.6pt}\selectfont
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\begin{center}
{\color{ink}\LARGE\bfseries Nontrivial common zeros of a quadratic and a cubic\\form in at least fourteen variables\\over certain \textit{p}-adic fields\par}
\medskip{\large Siyuan Li\par}\smallskip{\small\manuscriptstatus\par}
\end{center}

\begingroup\small \textbf{Abstract.} We prove that a quadratic form and a cubic form in at least fourteen variables have a nontrivial common zero over every $p$-adic field $K$ (a finite extension of $\mathbb Q_p$) whose residue field $\mathbb F_q$ has characteristic $p\ge 5$ and cardinality $q\ge 7$. This establishes the $p$-adic Artin-type conjecture for this pair of degrees in the stated range. More precisely, for every $n\ge 14$, any quadratic form $Q\in K[X_1,\dots,X_n]$ and any cubic form $C\in K[X_1,\dots,X_n]$ have such a zero in $K^n$. We allow zero polynomials and all degenerate and singular cases. In particular, for $K=\mathbb Q_p$ the conclusion holds unconditionally for every prime $p\ge 7$ and every $n\ge 14$. Apart from the stated classical results on individual forms, lattices and curves of low genus, the proof is self-contained and uses no previous theorem on mixed systems. First, we develop a theory of positive-gain reduction with linear multipliers over $K$ and weights $(\omega_1,\omega_2)$, where $\omega_1=\frac{19}{6},\ \omega_2=\frac{9}{4}$. The subspace Gauss lemma and a finite $u_1$-raising procedure show that over any $p$-adic field, a system in fourteen variables admitting an infinite chain of positive-gain reductions has a nontrivial zero. Second, we consider a reduced system modulo $\pi$ when $\operatorname{char}(\mathbb F_q)\ge 5,\ q\ge 7$. To avoid quantitative Bertini estimates for sections of general quartic hypersurfaces, we treat the degenerate rank-$4$ case by elimination, separate cases using translation kernels and quotient spaces, find zeros on the hyperplane $x_2=0$ when possible, and use cubic sections by affine isotropic planes. This gives a direct proof of the existence of a nonsingular $\mathbb F_q$-zero. Hensel's lemma for systems then lifts the zero to $K$.\par\endgroup


\Needspace{6\baselineskip}
\Heading{1 Introduction and main results}

Let $K$ be a $p$-adic field (a finite extension of $\mathbb Q_p$), and let $F_1,\dots,F_r\in K[X_1,\dots,X_n]$ be homogeneous polynomials of degrees $d_1,\dots,d_r$, respectively. In the preface to Artin's collected papers, Lang and Tate \hyperlink{ref1}{[1, Preface, p.~x]} report Artin's conjecture for a single form over $\mathbb Q_p$, the $C_2$ conjecture. It asserts that every form of degree $d$ in $n>d^2$ variables has a nontrivial zero. The sum-of-squares version for systems (see Zahid \hyperlink{ref20}{[20, p.~2441, eq.~(5)]} and \hyperlink{ref19}{[19, author's manuscript v1, p.~1]}) asks whether, for $n>\sum_{i=1}^r d_i^2$, the system $F_1=\cdots=F_r=0$ has a nontrivial common zero in $K^n$. Terjanian \hyperlink{ref16}{[16]} disproved the general conjecture with a quartic over $\mathbb Q_2$ in $18$ variables. By the Ax--Kochen theorem \hyperlink{ref2}{[2]} (see also Zahid \hyperlink{ref19}{[19, author's manuscript v1, p.~1]}), for fixed $(d_1,\dots,d_r)$ and fixed extension degree $[K:\mathbb Q_p]$, such a zero exists for all sufficiently large residue characteristics. Finding explicit thresholds for single forms and pairs of forms of low degree remains a central problem in local Diophantine geometry. For a single quadratic form, the classical sufficient bound is $n\ge 5$ (Hasse \hyperlink{ref8}{[8]}). For a single cubic form, $n\ge 10$ suffices. Dem'yanov \hyperlink{ref5}{[5]} treated residue characteristic different from $3$, and the results of Lewis \hyperlink{ref11}{[11]} and Springer \hyperlink{ref15}{[15]} cover all residue characteristics (compare Pourchet \hyperlink{ref21}{[21, Theorem~3, printed p.~18-02, Numdam PDF p.~3]}). For two quadratic forms, Dem'yanov \hyperlink{ref6}{[6]} first proved that $n\ge 9$ suffices. Birch, Lewis and Murphy \hyperlink{ref3}{[3]} later gave another proof.

For a quadratic form and a cubic form the sum-of-squares threshold is $n>2^2+3^2=13$, or equivalently $n\ge 14$. Zahid \hyperlink{ref19}{[19, arXiv:1001.1055v1, Theorem~1]} (published in J. London Math. Soc. (2) \textbf{84} (2011), no.~3, 612--630) extended Schmidt's \hyperlink{ref14}{[14]} $p$-adic minimization method and combined it over the residue field with a quantitative Bertini slicing estimate of Cafure and Matera \hyperlink{ref4}{[4, Corollary~3.2]} (cited in Zahid \hyperlink{ref19}{[19, author's manuscript v1, p.~18, Lemma~13]}). This gives the sufficient conditions $n\ge 14$ and $q>293$. Dumke \hyperlink{ref7}{[7]} (doctoral thesis, G\"ottingen, 2014, Theorem~2 in the introduction, printed p.~3, PDF p.~10, with proof in Chapter~4, PDF pp.~31--33) gave the sufficient conditions $n\ge 14$, $q>37$ and residue characteristic $p\ge 13$ (for $K=\mathbb Q_p$, this means $p\ge 41$). Assuming the stated classical results on individual forms, lattices and curves of low genus, we give a self-contained proof for residue characteristic $p\ge 5$ and $q\ge 7$ (in particular, over $\mathbb Q_p$ for all primes $p\ge 7$), independent of previous results on mixed systems. Zahid's \hyperlink{ref19}{[19]} condition $q>293$ also covers some extensions of residue characteristic $2,3$, so our theorem does not cover the full range of \hyperlink{ref19}{[19]}.

Throughout, we regard the zero polynomial as homogeneous of any prescribed degree.

\Needspace{4\baselineskip}\textbf{Theorem 1.1} (Main theorem). Let $K$ be any $p$-adic field whose residue field $\mathbb F_q$ has characteristic $p\ge 5$ and cardinality $q\ge 7$. For every positive integer $n\ge 14$, let $Q\in K[X_1,\dots,X_n]$ and $C\in K[X_1,\dots,X_n]$ be arbitrary homogeneous polynomials of degrees two and three, respectively, in the same variables. Either or both may be zero, and we allow cross terms, degeneracies and singularities. Then there exists a vector $x\in K^n\setminus\{0\}$ such that
\[
Q(x)=C(x)=0.
\]

\Needspace{4\baselineskip}\textbf{Corollary 1.2.} For every prime $p\ge 7$ and every positive integer $n\ge 14$, any quadratic form $Q\in\mathbb Q_p[X_1,\dots,X_n]$ and any cubic form $C\in\mathbb Q_p[X_1,\dots,X_n]$ have a nontrivial common zero in $\mathbb Q_p^n$.

Section~2 gives coordinate-free definitions of equivalence, the $h$-invariants, the translation kernel and the order. We then develop positive-gain reduction with linear multipliers over $K$ and weights $(\omega_1,\omega_2)$ given by $\omega_1=\frac{19}{6},\ \omega_2=\frac{9}{4}$. We prove that a single reduction preserves the existence of a nontrivial common zero in both directions, that the reduction relation is transitive and that gains add under composition. Using the subspace Gauss lemma, a finite $u_1$-raising procedure and the stated classical results on individual forms and lattices, we prove the following dichotomy over every $p$-adic field. A system in $14$ variables admitting an infinite chain of positive-gain reductions has a nontrivial $K$-zero. If the chain terminates, the resulting $\Omega$-reduced system, reduced modulo $\pi$, satisfies the $h$-invariant condition $(\star)$. Section~3 treats finite fields of characteristic $\ge 5$ and cardinality $q\ge 7$. Over such a field $\mathbb F_q$, we prove independently that every system satisfying $(\star)$ has a nonsingular $\mathbb F_q$-zero. We first prove a divisibility lemma, bounds from below for the number of nonsingular affine points on curves of low genus, and a theorem on nonsingular zeros of cubic forms of order $o(F)\ge 4$ outside a given hyperplane (Theorem~3.4). We then treat the cases $\operatorname{rank}(g)=4$ and $\operatorname{rank}(g)\ge 5$ separately. In the latter case, seeking zeros on $x_2=0$ reduces the problem to a residual normal form $(\dagger)$. Cubic sections by affine isotropic planes (Theorem~3.11) and a codimension argument using the $h$-invariants settle the remaining cases. Section~4 completes the proofs of Theorem~1.1 and Corollary~1.2 and identifies the precise limits of our method in residue characteristics $p\in\{2,3,5\}$.

\Needspace{6\baselineskip}
\Needspace{14\baselineskip}\Heading{2 Basic invariants and $p$-adic $(\omega_1,\omega_2)$-minimization}

\Subheading{2.1 Equivalence, the $h$-invariant, the translation kernel, and the order}

Let $\mathbb F$ be a field, put $V=\mathbb F^n$, and write $V^*$ for the space of linear forms on $V$. Throughout this section, $f$ denotes a homogeneous cubic polynomial and $g$ a homogeneous quadratic polynomial.

\entry{1.5}{1.}{\textbf{Equivalence.} Two cubic--quadratic pairs on $V$, say $(f,g)$ and $(f',g')$, are \textbf{equivalent} over $\mathbb F$ if there exist $\tau\in\mathrm{GL}(V)$ and a linear form $l\in V^*$ such that}
\[
f'(x)=(f-lg)(\tau x),\qquad g'(x)=g(\tau x).
\]
\follow{1.6500000000000001}{This defines an equivalence relation. Independently multiplying $f$ or $g$ by a nonzero scalar falls outside this definition, but also preserves the sets of common zeros and nonsingular common zeros, as well as all the invariants defined below.}

\entry{1.5}{2.}{\textbf{The $h$-invariant (minimum codimension of a subspace of vanishing).} For a single form $\phi\in\mathbb F[x_1,\dots,x_n]$, define}
\[
h(\phi) := \min\big\{\operatorname{codim}_V(W) : W\subset V\text{ is a linear subspace and }\phi|_W\equiv 0\text{ (as a polynomial)}\big\}.
\]
\follow{1.6500000000000001}{Equivalently, $h(\phi)$ is obtained by choosing $\tau\in\mathrm{GL}(V)$ such that $\phi(\tau x)$ belongs to the ideal $(x_1,\dots,x_h)\subset\mathbb F[x_1,\dots,x_n]$ and minimizing $h$ over all such choices (in particular, $h(0)=0$). For the system $(f,g)$, define}
\[
h(f,g) := \min\big\{\operatorname{codim}_V(W) : W\subset V\text{ is a linear subspace and }f|_W\equiv 0,\ g|_W\equiv 0\big\}.
\]
\follow{1.6500000000000001}{(Zahid's stated definition \hyperlink{ref19}{[19, author's manuscript v1, pp.~3, 9]} gives the quantifier above as ``for all systems equivalent to $F$''. His arguments use the existential formulation, namely the minimum codimension of a subspace of vanishing in a suitable choice of coordinates.) If $f|_W\equiv 0,\ g|_W\equiv 0$, then $(f-lg)|_W\equiv 0$ for every $l\in V^*$. Thus $h(g)$, $\min_{l\in V^*} h(f-lg)$, and $h(f,g)$ are invariant under $\mathbb F$-equivalence and under independent nonzero rescaling of the two forms. Moreover, suppose that a linear subspace $W\subset V$ satisfies $g|_W\equiv 0$. If $(f|_W)|_{W_1}\equiv 0$ on a subspace $W_1\subset W$, then $f|_{W_1}\equiv 0,\ g|_{W_1}\equiv 0$. Hence $\operatorname{codim}_W(W_1)=\operatorname{codim}_V(W_1)-\operatorname{codim}_V(W)\ge h(f,g)-\operatorname{codim}_V(W)$. Taking the minimum gives the restriction inequality}
\[
h(f|_W)\ge h(f,g)-\operatorname{codim}_V(W).
\]

\entry{1.5}{3.}{\textbf{The translation kernel $\ker(\phi)$ and the orders $o(\phi),\ o(f,g)$.} Over an arbitrary field $\mathbb F$, fix a degree $d\in\{2,3\}$. For a homogeneous form $\phi$ of this degree, define its \textbf{translation kernel} by}
\[
\ker(\phi) := \big\{u\in V : \phi(v+tu)=\phi(v)\text{ in the variables }(v,t)\text{ as a polynomial identity}\big\}.
\]
\follow{1.6500000000000001}{In \textbf{every characteristic}, $\ker(\phi)$ is a linear subspace of $V$. Indeed, if $u_1,u_2\in\ker(\phi)$ and $c_1,c_2\in\mathbb F$, the following holds as a polynomial identity in $(v,t)$: $\phi(v+t(c_1u_1+c_2u_2))=\phi((v+tc_1u_1)+tc_2u_2)=\phi(v+tc_1u_1)=\phi(v)$. Moreover, for any $u\in\ker(\phi)$ and $v\in V$, taking the gradient of the polynomial identity $\phi(v+u)=\phi(v)$ with respect to $v$ gives $\nabla\phi(v+u)=\nabla\phi(v)$.}

\follow{1.6500000000000001}{Suppose that $\operatorname{char}(\mathbb F)=0$ or $\operatorname{char}(\mathbb F)>d$ (that is, $\operatorname{char}(\mathbb F)\ne 2$ for quadratic forms, and $\operatorname{char}(\mathbb F)=0$ or $\operatorname{char}(\mathbb F)\ge 5$ for cubic forms). There is a unique symmetric $d$-linear form $M_\phi$ such that $\phi(v)=M_\phi(v,\dots,v)$. Taylor expansion gives the directional derivative $D_u\phi(v)=d\,M_\phi(u,v,\dots,v)$. Thus the translation kernel coincides with the kernel of the directional derivative:}
\[
\ker(\phi) = \{u\in V : D_u\phi\equiv 0\} = \{u\in V : M_\phi(u,v_1,\dots,v_{d-1})=0,\ \forall\,v_i\in V\}.
\]
\follow{1.6500000000000001}{For a single form $\phi$, define its \textbf{order} by}
\[
o(\phi) := \min\big\{r\in\mathbb Z_{\ge 0} : \exists\,\tau\in\mathrm{GL}(V)\text{ such that }\phi(\tau x)\text{ involves only }x_1,\dots,x_r\big\}.
\]
\follow{1.6500000000000001}{Extending a basis of $\ker(\phi)$ to a basis of $V$ shows that $o(\phi)=\dim(V/\ker(\phi))$ in every characteristic. On the quotient $V/\ker(\phi)$, the induced form $\bar\phi$ satisfies $o(\bar\phi)=\dim(V/\ker(\phi))$ and is therefore called \textbf{nondegenerate}. If $g$ is a quadratic form in odd characteristic, then $\ker(g)=\{u\in V:\nabla g(u)=0\}$, $o(g)=\operatorname{rank}(g)$, and $h(g)=\operatorname{rank}(g)-w(g)$, where $w(g)$ is the Witt index of $\bar g$ on $V/\ker(g)$ (the dimension of a maximal totally isotropic subspace). In general, $h(\phi)\le o(\phi)$.}

\follow{1.6500000000000001}{For a system $(f,g)$, define its \textbf{order} by}
\[
o(f,g) := \min\big\{m\in\mathbb Z_{\ge 0} : \exists\text{ a system equivalent to }(f,g)\text{, say }(f',g')\text{, involving only }x_1,\dots,x_m\big\}.
\]
\follow{1.6500000000000001}{The same basis extension argument gives $o(f,g)=\min_{l\in V^*}\dim\big(V/(\ker(f-lg)\cap\ker(g))\big)$ and $h(f,g)\le o(f,g)$. In particular, suppose that the ambient space of $(f,g)$ has dimension $m=o(f,g)$. Then for \textbf{every} $l\in V^*$ we have $\ker(f-lg)\cap\ker(g)=\{0\}$.}

\Subheading{2.2 Positive-gain reduction with linear multipliers over $K$ and the minimization theorem}

Let $K$ be any $p$-adic field, with ring of integers $\mathcal O_K$, uniformizer $\pi$, normalized valuation $v:K\to\mathbb Z\cup\{+\infty\}$ ($v(\pi)=1$), and residue field $\mathbb F_q=\mathcal O_K/\pi\mathcal O_K$. Fix $n=14$ and the weights
\[
\omega_1 := \frac{19}{6} > 3,\qquad \omega_2 := \frac{9}{4} > 2.
\]
For a nonzero polynomial $P\in K[z_1,\dots,z_s]$, define its content $c(P)\in\mathbb Z$ to be the minimum of the valuations of its coefficients, and set $c(0)=+\infty$. By Gauss's lemma over a discrete valuation ring, any $P,Q\in K[z_1,\dots,z_s]$ satisfy $c(PQ)=c(P)+c(Q)$.

\Needspace{4\baselineskip}\textbf{Definition 2.1} (The positive-gain reduction step). Let $(F,G),(F',G')\in\mathcal O_K[x_1,\dots,x_{14}]^2$, where $F,F'$ are cubic forms and $G,G'$ are quadratic forms. A \textbf{positive-gain reduction step} from $(F,G)$ to $(F',G')$, denoted by $(F,G)\succ_\Omega (F',G')$, exists if there are a matrix $\tau\in M_{14}(\mathcal O_K)\cap\mathrm{GL}_{14}(K)$, nonnegative integers $c_1,c_2\in\mathbb Z_{\ge 0}$, and a linear form \textbf{$L\in K[x_1,\dots,x_{14}]$} such that
\[
F'(x) = \pi^{-c_1}\big(F(\tau x)+L(\tau x)G(\tau x)\big)\in\mathcal O_K[x],\qquad
G'(x) = \pi^{-c_2}G(\tau x)\in\mathcal O_K[x],
\]
and the \textbf{gain} satisfies
\[
\gamma(\tau,c_1,c_2) := \omega_1 c_1 + \omega_2 c_2 - v(\det\tau) > 0.
\]
If $(F,G)\in\mathcal O_K[x_1,\dots,x_{14}]^2$ has no positive-gain successor (that is, there is no $(F',G')\in\mathcal O_K[x_1,\dots,x_{14}]^2$ satisfying $(F,G)\succ_\Omega (F',G')$), we call $(F,G)$ \textbf{$\Omega$-reduced}. If there is an infinite chain of positive-gain reduction steps
\[
(F,G) = (F^{(0)},G^{(0)}) \succ_\Omega (F^{(1)},G^{(1)}) \succ_\Omega (F^{(2)},G^{(2)}) \succ_\Omega \cdots,
\]
then we call $(F,G)$ \textbf{$\Omega$-bottomless}.

The relation $\succ_\Omega$ is not a strict partial order. For instance, the zero system $(0,0)$ satisfies $(0,0)\succ_\Omega (0,0)$ (take $\tau=I_{14},\ c_1=1,\ c_2=0,\ L=0$, with gain $\omega_1>0$). It thus admits a positive-gain loop and is $\Omega$-bottomless. For every system $(F,G)\in\mathcal O_K[x_1,\dots,x_{14}]^2$, either $(F,G)$ is $\Omega$-bottomless or there is no infinite positive-gain chain starting at $(F,G)$. In the latter case, starting at $(F^{(0)},G^{(0)})=(F,G)$ and successively choosing positive-gain successors always leads in finitely many steps (possibly $0$) to an $\Omega$-reduced system $(F^*,G^*)\in\mathcal O_K[x_1,\dots,x_{14}]^2$.

\textbf{Remark 2.2} (Why Definition 2.1 allows $L\in K[x]$). Zahid \hyperlink{ref19}{[19, author's manuscript v1, pp.~2, 5--7]} requires the $(1,2)$ entry of the reduction matrix to have the form $\pi^{-c_1}G_{12}(x)$ with $G_{12}\in\mathcal O_K[x]$. When the steps $F^{(1)}=T_1 F_{\tau_1}$ and $F^{(2)}=T_2 F^{(1)}_{\tau_2}$ are composed, however, the resulting $(1,2)$ factor is $G_{12,1}(\tau_2 x)+\pi^{c_1-c_2}G_{12,2}(x)$, which for $c_1<c_2$ need not belong to $\mathcal O_K[x]$. For example, take $G(y)=y_1y_2+y_3^2+y_4^2$ and $F(y)=y_1^3+y_2^3+y_3^3+y_4^3$ (with $n=14$), and fix any integer $k\ge 1$. In the first step take $L_1=0,\ c_1=0,\ c_2=2k$ and $\tau_1:(y_1,y_2,y_3,y_4,y_{\ge 5})=(x_1,\pi^{2k}(x_1+x_2),\pi^k x_3,\pi^k x_4,x_{\ge 5})$ (so $v(\det\tau_1)=4k$). The gain is $2k\omega_2-4k=\frac{k}{2}>0$, and the resulting forms are $G^{(1)}=x_1^2+x_1x_2+x_3^2+x_4^2$ and $F^{(1)}=x_1^3+\pi^{6k}(x_1+x_2)^3+\pi^{3k}(x_3^3+x_4^3)$. In the second step take $L_2=-x_1,\ c'_1=1,\ c'_2=0$ and $\tau_2=\operatorname{diag}(1,\pi,\pi,\pi,1,\dots,1)$ (so $v(\det\tau_2)=3$). The gain is $\omega_1-3=\frac{1}{6}>0$, and $F^{(2)}=\pi^{-1}(F^{(1)}_{\tau_2}-x_1 G^{(1)}_{\tau_2})\in\mathcal O_K[x]$. Yet the $(1,2)$ factor of the composite is $-\pi^{-2k}x_1\notin\mathcal O_K[x]$. Moreover, even if each step satisfies $G_{12,k}\in\mathcal O_K[x]$, after the change of variables $y=\tau_k x\in\Lambda_k=\tau_k\mathcal O_K^n$ the polynomial $G_{12,k}(\tau_k^{-1}y)$ takes, at each lattice point $y\in\Lambda_k$, a value in $\mathcal O_K$, but its coefficients in the ambient coordinates $y$ need not lie in $\mathcal O_K$. One therefore cannot pass directly to a limit in $R_{1,k}(y)=F(y)+G_{12,k}(\tau_k^{-1}y)G(y)$ by invoking compactness in $\mathcal O_K[y]$. Definition 2.1 allows $L\in K[x]$, and Theorem 2.4 uses the subspace Gauss lemma and the $u_1$-raising procedure to avoid both difficulties.

\Needspace{4\baselineskip}\textbf{Lemma 2.3} (Preservation of zeros in both directions, transitivity, and arbitrarily large gain).
\entry{1.5}{1.}{If $(F,G)\succ_\Omega (F',G')$, then $(F,G)$ has a nontrivial common zero in $K^{14}$ if and only if $(F',G')$ has a nontrivial common zero in $K^{14}$.}
\entry{1.5}{2.}{The relation $\succ_\Omega$ is transitive, and gains add. If $(F,G)\succ_\Omega (F_1,G_1)$ via $(\tau_1,c_1,c_2,L_1)$ and $(F_1,G_1)\succ_\Omega (F_2,G_2)$ via $(\tau_2,c'_1,c'_2,L_2)$, then $(F,G)\succ_\Omega (F_2,G_2)$ with gain $\gamma(\tau_1,c_1,c_2)+\gamma(\tau_2,c'_1,c'_2)>0$.}
\entry{1.5}{3.}{If $(F,G)\in\mathcal O_K[x_1,\dots,x_{14}]^2$ is $\Omega$-bottomless, then for every positive integer $k\ge 1$ there exists a tuple $(\tau_k,c_{1,k},c_{2,k},L_k)$ with $\tau_k\in M_{14}(\mathcal O_K)\cap\mathrm{GL}_{14}(K),\ c_{1,k},c_{2,k}\in\mathbb Z_{\ge 0},\ L_k\in K[x]$ such that}
\[
\omega_1 c_{1,k}+\omega_2 c_{2,k}-v(\det\tau_k)\ge k,\qquad
c\big(G(\tau_k z)\big)\ge c_{2,k},\qquad
c\big(F(\tau_k z)+L_k(\tau_k z)G(\tau_k z)\big)\ge c_{1,k}.
\]

\textbf{Proof.} (1) Suppose that $(F,G)\succ_\Omega (F',G')$ via $(\tau,c_1,c_2,L)$. The matrix $\tau\in\mathrm{GL}_{14}(K)$ is invertible over $K$, and the scalars $\pi^{-c_1},\pi^{-c_2}\in K^\times$ are nonzero. If $x\in K^{14}\setminus\{0\}$ satisfies $F'(x)=G'(x)=0$, set $y:=\tau x\in K^{14}\setminus\{0\}$. Then $G(y)=\pi^{c_2}G'(x)=0$, whence $L(y)G(y)=0$ and $F(y)=F(y)+L(y)G(y)=\pi^{c_1}F'(x)=0$. Conversely, if $y\in K^{14}\setminus\{0\}$ satisfies $F(y)=G(y)=0$, set $x:=\tau^{-1}y\in K^{14}\setminus\{0\}$. Then $G'(x)=\pi^{-c_2}G(y)=0$ and $F'(x)=\pi^{-c_1}(F(y)+L(y)G(y))=0$.

(2) Set $\tau:=\tau_1\tau_2\in M_{14}(\mathcal O_K)\cap\mathrm{GL}_{14}(K)$, $c_1^{\mathrm{tot}}:=c_1+c'_1$, and $c_2^{\mathrm{tot}}:=c_2+c'_2$, and define the linear form
\[
L_{\mathrm{new}}(y):=L_1(y)+\pi^{c_1-c_2}L_2(\tau_1^{-1}y)\in K[y].
\]
Substituting these expressions into the two forms gives $G_2(x)=\pi^{-c_2^{\mathrm{tot}}}G(\tau x)\in\mathcal O_K[x]$ and $F_2(x)=\pi^{-c_1^{\mathrm{tot}}}(F(\tau x)+L_{\mathrm{new}}(\tau x)G(\tau x))\in\mathcal O_K[x]$. Since $v(\det(\tau_1\tau_2))=v(\det\tau_1)+v(\det\tau_2)$, the total gain is the sum of the gains of the two steps.

(3) Since $12\omega_1=38,\ 12\omega_2=27\in\mathbb Z$, each positive-gain step has gain at least $\frac{1}{12}$. Applying (2) repeatedly to the first $12k$ steps of an infinite positive-gain chain gives total gain $\ge k$.$\square$

Before proving Theorem 2.4, we recall two classical local results from Schmidt \hyperlink{ref14}{[14, Lemmas 8, 10]}, also stated by Zahid \hyperlink{ref19}{[19, author's manuscript v1, p.~6, Lemmas 2--3]}.
\entry{1.5}{\textbullet}{\textbf{Schmidt's extraction lemma for linear forms} (\hyperlink{ref14}{[14, Lemma 8]}). Let $A_1,\dots,A_l$ and $B_1,\dots,B_m$ be linear forms on $\mathbb Z^N$ with integer coefficients, and suppose that $\{\mathbf x^{(k)}\}_{k\ge 1}\subset\mathbb Z^N$ satisfies $A_i(\mathbf x^{(k)})\ge 0$ ($\forall i,k$). Then there exist a subsequence $\{\mathbf y^{(k)}\}$, a constant $B$, and an integer vector $\mathbf a\in\mathbb Z^N$ satisfying $A_i(\mathbf a)\ge 0$ ($\forall i$), such that for each index with $B_j(\mathbf a)>0$ we have $\lim_{k\to\infty} B_j(\mathbf y^{(k)})=+\infty$, and for each index with $B_j(\mathbf a)\le 0$ we have $B_j(\mathbf y^{(k)})\le B$.}
\entry{1.5}{\textbullet}{\textbf{Smith normal form for $\mathcal O_K$-lattices} (\hyperlink{ref14}{[14, Lemma 10]}). For every full-rank sublattice $\Lambda\subset\mathcal O_K^n$, one can choose a basis of $\mathcal O_K^n$, say $(\mathbf v_1,\dots,\mathbf v_n)$, and nonnegative integers $0\le u_1\le\cdots\le u_n$ such that $\Lambda=\bigoplus_{j=1}^n\mathcal O_K\pi^{u_j}\mathbf v_j$ and $\sum_{j=1}^n u_j=\operatorname{length}_{\mathcal O_K}(\mathcal O_K^n/\Lambda)=\log_q\#(\mathcal O_K^n/\Lambda)=v(\det A)$, where the columns of the matrix $A$ form a basis of $\Lambda$ over $\mathcal O_K$ ($v(\pi)=1$).}

Finally, the classical variable bounds for single forms hold over any $p$-adic field $K$. Every quadratic form in $5$ variables over $K$ has a nontrivial zero (Hasse \hyperlink{ref8}{[8]}). Every cubic form in $10$ variables over $K$ has a nontrivial zero (Lewis \hyperlink{ref11}{[11]} and Springer \hyperlink{ref15}{[15]} for all residue characteristics, with the case of residue characteristic different from $3$ proved earlier by Dem'yanov \hyperlink{ref5}{[5]}). See also Pourchet \hyperlink{ref21}{[21, Theorem 3, p.~18-02 of the original publication, p.~3 of the Numdam PDF]}.

\Needspace{4\baselineskip}\textbf{Theorem 2.4} (Existence of zeros of $\Omega$-bottomless systems). Let $K$ be any $p$-adic field, and suppose that $(F,G)\in\mathcal O_K[x_1,\dots,x_{14}]^2$ is $\Omega$-bottomless, with $F$ cubic and $G$ quadratic. Then $(F,G)$ has a nontrivial common zero in $K^{14}$.

\textbf{Proof.} Throughout the paper we distinguish basis vectors from integer exponents. We use boldface for the vectors $\mathbf v_{j,k},\mathbf v_j\in\mathcal O_K^{14}$ and ordinary type for the integer exponents $u_{j,k},u'_{1,k},a_j,a'_1\in\mathbb Z_{\ge 0}$.

By Lemma 2.3(3), for each positive integer $k\ge 1$ we may choose $(\tau_k,c_{1,k},c_{2,k},L_k)$ such that $\Phi_k:=\omega_1 c_{1,k}+\omega_2 c_{2,k}-v(\det\tau_k)\ge k$. Applying the Smith normal form to the sublattice $\tau_k\mathcal O_K^{14}\subset\mathcal O_K^{14}$, we obtain a basis of $\mathcal O_K^{14}$, say $(\mathbf v_{1,k},\dots,\mathbf v_{14,k})$, and integers $0\le u_{1,k}\le u_{2,k}\le\cdots\le u_{14,k}$ such that $\tau_k\mathcal O_K^{14}=\bigoplus_{j=1}^{14}\mathcal O_K\pi^{u_{j,k}}\mathbf v_{j,k}$ and $\sum_{j=1}^{14} u_{j,k}=v(\det\tau_k)$. Since right multiplication by an element of $\mathrm{GL}_{14}(\mathcal O_K)$ preserves polynomial content, we may assume that $\tau_k e_j=\pi^{u_{j,k}}\mathbf v_{j,k}$ for $1\le j\le 14$. By compactness of $\mathrm{GL}_{14}(\mathcal O_K)$, we may pass to a subsequence along which, for each $1\le j\le 14$, we have $\mathbf v_{j,k}\to \mathbf v_j\in\mathcal O_K^{14}$, where $(\mathbf v_1,\dots,\mathbf v_{14})$ is a basis of $\mathcal O_K^{14}$. For $1\le s\le 14$, write $W_s:=\mathrm{span}_K(\mathbf v_1,\dots,\mathbf v_s)\subset K^{14}$.

We first prove the following \textbf{subspace Gauss lemma}. Suppose that for some subsequence we can choose $s\in\{2,5\}$ and nonnegative integers $0\le u'_{1,k}\le u'_{2,k}\le\cdots\le u'_{14,k}$ and $c'_{2,k}\in\mathbb Z_{\ge 0}$ such that, on setting $\tau'_k e_j:=\pi^{u'_{j,k}}\mathbf v_{j,k}$, we have $c(G(\tau'_k z))\ge c'_{2,k}$ and $c(F(\tau'_k z)+L_k(\tau'_k z)G(\tau'_k z))\ge c_{1,k}$. Suppose also that along this subsequence $c_{1,k}-3u'_{s,k}\to +\infty$. When $s=2$, assume in addition that $c'_{2,k}-2u'_{2,k}\to +\infty$. Then $(F,G)$ has a nontrivial common zero in $W_s$.

\emph{Proof of the subspace Gauss lemma.} Set $z_{s+1}=\cdots=z_{14}=0$ and define
\[
\tilde F_k(z_1,\dots,z_s):=F\Big(\sum_{j=1}^s z_j\mathbf v_{j,k}\Big),\quad
\tilde G_k(z_1,\dots,z_s):=G\Big(\sum_{j=1}^s z_j\mathbf v_{j,k}\Big)\in\mathcal O_K[z_1,\dots,z_s],
\]
and the linear form $\lambda_k(z_1,\dots,z_s):=\sum_{j=1}^s L_k(\mathbf v_{j,k})z_j\in K[z_1,\dots,z_s]$. For any $1\le i\le j\le l\le s$, the coefficient of $z_i z_j z_l$ in $F(\tau'_k z)+L_k(\tau'_k z)G(\tau'_k z)$ is precisely $\pi^{u'_{i,k}+u'_{j,k}+u'_{l,k}}$ times its coefficient in $\tilde F_k+\lambda_k\tilde G_k$. Since $u'_{i,k}+u'_{j,k}+u'_{l,k}\le 3u'_{s,k}$, it follows that
\[
c\big(\tilde F_k+\lambda_k\tilde G_k\big) \ge c_{1,k}-3u'_{s,k} \longrightarrow +\infty.
\]
Set $m_k:=\max(0,-c(\lambda_k))\in\mathbb Z_{\ge 0}$.
\entry{1.5}{\textbullet}{If $\{m_k\}$ has a bounded subsequence, then along a further subsequence we have $\lambda_k\to\lambda\in K[z_1,\dots,z_s]$. Passing to the limit gives $F|_{W_s}+\lambda\cdot G|_{W_s}\equiv 0$. When $s=5$, the local solubility theorem for quadratic forms in $5$ variables (Hasse \hyperlink{ref8}{[8]}) gives a nontrivial zero of $G|_{W_5}$, which is also a zero of $F$. When $s=2$, the bound $c(\tilde G_k)\ge c'_{2,k}-2u'_{2,k}\to +\infty$ implies $G|_{W_2}\equiv 0$ and hence $F|_{W_2}\equiv 0$, so every point of $W_2\setminus\{0\}$ is a common zero.}
\entry{1.5}{\textbullet}{If $m_k\to +\infty$, write $\lambda_k=\pi^{-m_k}\hat\lambda_k$, where $\hat\lambda_k\in\mathcal O_K[z_1,\dots,z_s]$ is primitive (that is, $c(\hat\lambda_k)=0$). Since $c(\tilde F_k)\ge 0$, for all sufficiently large indices we have $c(\hat\lambda_k\cdot(\pi^{-m_k}\tilde G_k))\ge 0$, so Gauss's lemma gives $\hat G_k:=\pi^{-m_k}\tilde G_k\in\mathcal O_K[z_1,\dots,z_s]$. By compactness of $\mathcal O_K$, we may pass to a subsequence along which $\hat\lambda_k\to\hat\lambda\in\mathcal O_K[z_1,\dots,z_s]\setminus\pi\mathcal O_K[z_1,\dots,z_s]$ (a nonzero linear form) and $\hat G_k\to\hat G\in\mathcal O_K[z_1,\dots,z_s]$. Thus $F|_{W_s}+\hat\lambda\cdot\hat G\equiv 0$ and $G|_{W_s}=\lim\pi^{m_k}\hat G_k\equiv 0$. Since $s\ge 2$, the subspace $\ker(\hat\lambda)\subset W_s$ has dimension $s-1\ge 1$. Both $F$ and $G$ vanish identically on this subspace, giving a nontrivial common zero.}

To complete the proof of Theorem 2.4, we distinguish two cases according to whether $F(\mathbf v_1)$ vanishes.

\textbf{Case 1. $F(\mathbf v_1)=0$.} Apply Schmidt's extraction lemma for linear forms to the sequence of integer vectors $\mathbf x^{(k)}=(u_{1,k},\dots,u_{14,k},c_{1,k},c_{2,k})\in\mathbb Z^{16}$, taking $u_1,\ u_{j+1}-u_j\ (1\le j\le 13),\ c_1,\ c_2$ as the nonnegative linear forms and $B_0=38c_1+27c_2-12\sum_{j=1}^{14} u_j,\ c_2-2u_1,\ c_1-3u_5,\ c_2-2u_{10}$ as the target linear forms. Since $B_0(\mathbf x^{(k)})\ge 12k\to +\infty$, the resulting integer vector $\mathbf a=(a_1,\dots,a_{14},b_1,b_2)\in\mathbb Z^{16}$ must satisfy $B_0(\mathbf a)>0$. Thus $0\le a_1\le\cdots\le a_{14},\ b_1,b_2\ge 0$ and $\frac{19}{6}b_1+\frac{9}{4}b_2>\sum_{j=1}^{14} a_j$.
\entry{1.5}{\textbullet}{If $2a_{10}<b_2$, then $c_{2,k}-2u_{10,k}\to +\infty$ along the subsequence, so $c(G(\sum_{j=1}^{10} z_j\mathbf v_{j,k}))\ge c_{2,k}-2u_{10,k}\to +\infty$. Passing to the limit gives $G|_{W_{10}}\equiv 0$. By the local solubility theorem for cubic forms in $10$ variables (Lewis \hyperlink{ref11}{[11]}, Springer \hyperlink{ref15}{[15]}), $F|_{W_{10}}$ has a nontrivial zero, which is therefore a common zero.}
\entry{1.5}{\textbullet}{If $2a_1<b_2$, then $v(G(\mathbf v_{1,k}))\ge c_{2,k}-2u_{1,k}\to +\infty$ along the subsequence, giving $G(\mathbf v_1)=0$. Together with $F(\mathbf v_1)=0$, this yields the common zero $\mathbf v_1\ne 0$.}
\entry{1.5}{\textbullet}{If $3a_5<b_1$, then $c_{1,k}-3u_{5,k}\to +\infty$ along the subsequence, so the subspace Gauss lemma with $s=5$ gives a common zero.}
\entry{1.5}{\textbullet}{Otherwise, we have all three inequalities $2a_1\ge b_2,\ 2a_{10}\ge b_2,\ 3a_5\ge b_1$. If $b_2/2\le b_1/3$, then}
\[
\sum_{j=1}^{14} a_j \ge 4a_1+9a_5+a_{14} \ge \frac{9}{2}a_1+\frac{19}{2}a_5 \ge \frac{9}{4}b_2+\frac{19}{6}b_1,
\]
\follow{1.1}{a contradiction. If $b_1/3\le b_2/2$, then $2a_1\ge b_2$ implies $a_1\ge b_2/2\ge b_1/3$, that is, $3a_1\ge b_1$. Thus}
\[
\sum_{j=1}^{14} a_j \ge 9a_1+4a_{10}+a_{14} \ge \frac{19}{2}a_1+\frac{9}{2}a_{10} \ge \frac{19}{6}b_1+\frac{9}{4}b_2,
\]
\follow{1.1}{again a contradiction.}

\textbf{Case 2. $F(\mathbf v_1)\ne 0$.} Write $\kappa:=v(F(\mathbf v_1))\in\mathbb Z_{\ge 0}$. Since $\mathbf v_{1,k}\to\mathbf v_1$, we have $v(F(\mathbf v_{1,k}))=\kappa$ for all sufficiently large indices. For each sufficiently large $k$, fix $(\mathbf v_{1,k},\dots,\mathbf v_{14,k})$, $u_{2,k},\dots,u_{14,k}$, $c_{1,k}$ and $L_k$. Starting from $(u'_1,c'_2):=(u_{1,k},c_{2,k})$, we iterate the following \textbf{$u_1$-raising procedure}, maintaining the four invariants
\[
\begin{aligned}
\text{(I1)}\ & u_{1,k}\le u'_1\le u_{2,k}; &\qquad
\text{(I2)}\ & c\big(G(\tau' z)\big)\ge c'_2; \\
\text{(I3)}\ & c\big(F(\tau' z)+L_k(\tau' z)G(\tau' z)\big)\ge c_{1,k}; &\qquad
\text{(I4)}\ & \Phi':=\omega_1 c_{1,k}+\omega_2 c'_2-\Big(u'_1+\sum_{j=2}^{14} u_{j,k}\Big)\ge \Phi_k\ge k,
\end{aligned}
\]
where $\tau' e_1:=\pi^{u'_1}\mathbf v_{1,k}$ and $\tau' e_j:=\pi^{u_{j,k}}\mathbf v_{j,k}$ for $j\ge 2$. Set $\Delta':=\min(c_{1,k}-3u'_1,\ u_{2,k}-u'_1)$. As long as $\Delta'\ge 4\kappa+3$, perform one step as follows, using the values $(u'_1,c'_2)$ before the update.
\entry{1.5}{1.}{Take $z=e_1$. Since $v(\pi^{3u'_1}F(\mathbf v_{1,k}))=3u'_1+\kappa<c_{1,k}$, the ultrametric inequality and (I3) give $v(\pi^{u'_1}L_k(\mathbf v_{1,k}))+v(\pi^{2u'_1}G(\mathbf v_{1,k}))=3u'_1+\kappa$. Write $r':=\min_{1\le j\le 14} v(\pi^{u'_j}L_k(\mathbf v_{j,k}))\in\mathbb Z$, where $u'_j=u_{j,k}$ for $j\ge 2$. By (I2), we have $r'\le 3u'_1+\kappa-c'_2$, that is, $3u'_1-r'\ge c'_2-\kappa$.}
\entry{1.5}{2.}{Define the primitive linear form $\tilde L'(z):=\pi^{-r'}L_k(\tau' z)\in\mathcal O_K[z]$, so that $c(\tilde L')=0$. By (I1), we have $c(F(\tau' z))\ge 3u'_1$. In view of (I3) and $c_{1,k}>3u'_1$, Gauss's lemma now yields $c(G(\tau' z))\ge 3u'_1-r'$. Write $\bar G'(z):=\pi^{-(3u'_1-r')}G(\tau' z)\in\mathcal O_K[z]$ and $\bar F'(z):=\pi^{-3u'_1}F(\tau' z)\in\mathcal O_K[z]$. In $F(\tau' z)$, the coefficient of every monomial other than $z_1^3$ has valuation $\ge 2u'_1+u_{2,k}=3u'_1+(u_{2,k}-u'_1)$. Thus $\bar F'(z)\equiv F(\mathbf v_{1,k})z_1^3\pmod{\pi^{\Delta'}}$, and hence}
\[
\tilde L'(z)\bar G'(z) \equiv -F(\mathbf v_{1,k})z_1^3 \pmod{\pi^{\Delta'}}.
\]
\entry{1.5}{3.}{Write $\tilde L'(z)=\alpha z_1+L'(z_2,\dots,z_{14})$ and $\bar G'(z)=\beta z_1^2+z_1 H(z_2,\dots,z_{14})+Q(z_2,\dots,z_{14})$, and set $p_0:=v(\alpha),\ q_0:=v(\beta)$ and $d_L:=c(L'),\ d_H:=c(H),\ d_Q:=c(Q)$, allowing the value $+\infty$. Since $\Delta'>\kappa$, comparison of the coefficients of $z_1^3$ gives $p_0+q_0=\kappa$. By comparing the coefficients of $z_1^2,z_1^1,z_1^0$ and applying Gauss's lemma, we obtain}
\[
\text{(i)}\ c(\alpha H+\beta L')\ge\Delta';\qquad
\text{(ii)}\ c(\alpha Q+L' H)\ge\Delta';\qquad
\text{(iii)}\ d_L+d_Q\ge\Delta'.
\]
\follow{1.6500000000000001}{Set $t:=\lfloor\frac{\Delta'-\kappa}{3}\rfloor\ge\kappa+1\ge 1$. We consider three cases.}
\entry{3.1500000000000004}{\textbullet}{If $p_0+d_H\ge\Delta'$, then $d_H\ge\Delta'-\kappa\ge t$. By (i), we have $d_L\ge\Delta'-\kappa$, whence $d_L+d_H\ge 2\Delta'-2\kappa>\Delta'$. Now (ii) gives $d_Q\ge\Delta'-\kappa\ge 2t$.}
\entry{3.1500000000000004}{\textbullet}{If $p_0+d_H<\Delta'$ and $d_L+d_H\ge\Delta'$, then (i) gives $d_H=d_L+q_0-p_0$. Thus $2d_H\ge\Delta'+q_0-p_0\ge\Delta'-\kappa$, that is, $d_H\ge\frac{\Delta'-\kappa}{2}\ge t$. Now (ii) gives $d_Q\ge\Delta'-\kappa\ge 2t$.}
\entry{3.1500000000000004}{\textbullet}{If $p_0+d_H<\Delta'$ and $d_L+d_H<\Delta'$, then (i) and (ii) give $d_H=d_L+q_0-p_0$ and $d_Q=2d_L+q_0-2p_0$. Substituting into (iii) yields $3d_L+q_0-2p_0\ge\Delta'$. Hence $3d_H\ge\Delta'+2q_0-p_0\ge\Delta'-\kappa$ and $3d_Q\ge 2\Delta'+q_0-2p_0\ge 2\Delta'-2\kappa$, so $d_H\ge t$ and $d_Q\ge 2t$.}
\follow{1.6500000000000001}{In all three cases we obtain $d_H\ge t$ and $d_Q\ge 2t$.}
\entry{1.5}{4.}{Using the values $(u'_1,c'_2,r')$ before the update, set}
\[
u_1^{\mathrm{new}} := u'_1+t,\qquad c_2^{\mathrm{new}} := (3u'_1-r')+2t.
\]
\follow{1.6500000000000001}{Since $t\le\frac{u_{2,k}-u'_1-\kappa}{3}\le u_{2,k}-u'_1$, the update preserves (I1). The substitution $z_1\mapsto\pi^t z_1$ does not decrease polynomial content and thus preserves (I3). Making this substitution in $G(\tau' z)=\pi^{3u'_1-r'}\bar G'(z)$ gives}
\[
G(\tau'_{\mathrm{new}} z)=\pi^{3u'_1-r'}\big(\beta\pi^{2t}z_1^2+\pi^t z_1 H(z_2,\dots,z_{14})+Q(z_2,\dots,z_{14})\big),
\]
\follow{1.6500000000000001}{where each of the three terms has content $\ge (3u'_1-r')+2t=c_2^{\mathrm{new}}$, so (I2) is preserved. Moreover, $3u'_1-r'\ge c'_2-\kappa$ implies $c_2^{\mathrm{new}}-c'_2\ge 2t-\kappa>0$ (hence $c_2^{\mathrm{new}}>c'_2\ge 0$), and}
\[
\Phi_{\mathrm{new}}-\Phi' = \omega_2(c_2^{\mathrm{new}}-c'_2)-t \ge \frac{9}{4}(2t-\kappa)-t = \frac{7}{2}t-\frac{9}{4}\kappa \ge \frac{5}{4}\kappa+\frac{7}{2} > 0,
\]
\follow{1.6500000000000001}{so (I4) is preserved.}

At every step, $u'_1$ increases by at least $1$ and remains bounded above by $u_{2,k}$. Thus the iteration stops after finitely many steps and gives a pair $(u'_{1,k},c'_{2,k})$ that satisfies (I1)--(I4) as well as $\min(c_{1,k}-3u'_{1,k},\ u_{2,k}-u'_{1,k})<4\kappa+3$. Apply Schmidt's extraction lemma for linear forms to $\mathbf x'^{(k)}=(u'_{1,k},u_{2,k},\dots,u_{14,k},c_{1,k},c'_{2,k})\in\mathbb Z^{16}$, taking $u'_1,\ u_2-u'_1,\ u_{j+1}-u_j\ (2\le j\le 13),\ c_1,\ c'_2$ as the nonnegative linear forms and $B_0=38c_1+27c'_2-12(u'_1+\sum_{j=2}^{14} u_j),\ B_1=c_1-3u'_1,\ B_2=u_2-u'_1,\ B_3=c_1-3u_2,\ B_4=c'_2-2u_2,\ B_5=c_1-3u_5,\ B_6=c'_2-2u_{10}$ as the target linear forms. We obtain an integer vector $\mathbf a'=(a'_1,a_2,\dots,a_{14},b_1,b'_2)$ satisfying $0\le a'_1\le a_2\le\cdots\le a_{14},\ b_1,b'_2\ge 0$ and $\frac{19}{6}b_1+\frac{9}{4}b'_2>a'_1+\sum_{j=2}^{14} a_j$. Since the terminal tuples satisfy $\min(B_1(\mathbf x'^{(k)}),B_2(\mathbf x'^{(k)}))<4\kappa+3$, the values $B_1(\mathbf a')$ and $B_2(\mathbf a')$ cannot both be positive. As $B_2(\mathbf a')=a_2-a'_1\ge 0$, we conclude that \textbf{if $3a'_1<b_1$, then necessarily $a'_1=a_2$}.
\entry{1.5}{\textbullet}{Suppose $b_1/3\le b'_2/2$. If $2a_{10}<b'_2$, then $G|_{W_{10}}\equiv 0$, and the local solubility theorem for cubic forms in $10$ variables (Lewis \hyperlink{ref11}{[11]}, Springer \hyperlink{ref15}{[15]}) gives a common zero. If $3a'_1<b_1$, then $a'_1=a_2$. Hence $3a_2<b_1$ and $2a_2<\frac{2}{3}b_1\le b'_2$, that is, $B_3(\mathbf a')>0$ and $B_4(\mathbf a')>0$, so the subspace Gauss lemma with $s=2$ gives a common zero. Otherwise $3a'_1\ge b_1$ and $2a_{10}\ge b'_2$, whence $a'_1+\sum_{j=2}^{14} a_j\ge 9a'_1+4a_{10}+a_{14}\ge\frac{19}{2}a'_1+\frac{9}{2}a_{10}\ge\frac{19}{6}b_1+\frac{9}{4}b'_2$, a contradiction.}
\entry{1.5}{\textbullet}{Suppose $b'_2/2\le b_1/3$. If $3a_5<b_1$, the subspace Gauss lemma with $s=5$ gives a common zero. If $2a'_1<b'_2$, then $3a'_1<\frac{3}{2}b'_2\le b_1$ and hence $a'_1=a_2$. Thus $3a_2<b_1$ and $2a_2<b'_2$, so the subspace Gauss lemma with $s=2$ gives a common zero. Otherwise $2a'_1\ge b'_2$ and $3a_5\ge b_1$, whence $a'_1+\sum_{j=2}^{14} a_j\ge 4a'_1+9a_5+a_{14}\ge\frac{9}{2}a'_1+\frac{19}{2}a_5\ge\frac{9}{4}b'_2+\frac{19}{6}b_1$, a contradiction. $\square$}

\Needspace{4\baselineskip}\textbf{Proposition 2.5} (Invariants of $\Omega$-reduced systems modulo $\pi$ and Hensel lifting for systems). Let $(F,G)\in\mathcal O_K[x_1,\dots,x_{14}]^2$, with $F$ cubic and $G$ quadratic, and let $(f,g)\in\mathbb F_q[x_1,\dots,x_{14}]^2$ be its reduction modulo $\pi$.
\entry{1.5}{1.}{If $(F,G)$ is $\Omega$-reduced, then $(f,g)$ satisfies}
\[
h(g)\ge 3,\qquad h(f-lg)\ge 4\quad(\forall\,l\in(\mathbb F_q^{14})^*),\qquad h(f,g)\ge 6. \tag{$\star$}
\]
\entry{1.5}{2.}{If $(f,g)$ has a nonsingular common zero over $\mathbb F_q$, say $x^{(0)}\in\mathbb F_q^{14}\setminus\{0\}$ (that is, $f(x^{(0)})=g(x^{(0)})=0$ and $\operatorname{rank}_{\mathbb F_q}\binom{\nabla f(x^{(0)})}{\nabla g(x^{(0)})}=2$), then there exists $x^*\in\mathcal O_K^{14}$ such that $x^*\equiv x^{(0)}\pmod\pi$ (hence $x^*\ne 0$) and $F(x^*)=G(x^*)=0$.}

\textbf{Proof.} (1) We argue by contradiction. If $h(g)\le 2$, use the definition in Section 2.1 to choose $\bar\tau\in\mathrm{GL}_{14}(\mathbb F_q)$ such that $g(\bar\tau x)\in (x_1,x_2)$. Lift $\bar\tau$ to $\tau_0\in\mathrm{GL}_{14}(\mathcal O_K)$ and set $\tau:=\tau_0\operatorname{diag}(\pi,\pi,1,\dots,1)$, so that $v(\det\tau)=2$. Then setting $F':=F_\tau,\ G':=\pi^{-1}G_\tau\in\mathcal O_K[x]$ gives a positive-gain reduction step since $\omega_2-2=\frac{1}{4}>0$, contradicting the assumption that the system is $\Omega$-reduced. Similarly, if there exists $l$ such that $h(f-lg)\le 3$, lift $l$ to $L\in\mathcal O_K[x]$ and take $\tau:=\tau_0\operatorname{diag}(\pi,\pi,\pi,1,\dots,1)$. Setting $F':=\pi^{-1}(F_\tau-L_\tau G_\tau),\ G':=G_\tau$ gives a gain of $\omega_1-3=\frac{1}{6}>0$, a contradiction. If $h(f,g)\le 5$, take $\tau:=\tau_0\operatorname{diag}(\pi,\pi,\pi,\pi,\pi,1,\dots,1)$ and $F':=\pi^{-1}F_\tau,\ G':=\pi^{-1}G_\tau$. The gain is $\omega_1+\omega_2-5=\frac{5}{12}>0$, again a contradiction.

(2) Permute the coordinates so that the $2\times 2$ submatrix $J_0:=\frac{\partial(F,G)}{\partial(x_1,x_2)}(x^{(0)})$ is invertible over $\mathbb F_q$. Choose any integral lift of the residue class $x^{(0)}$, say $\tilde x^{(0)}=(\tilde x^{(0)}_1,\dots,\tilde x^{(0)}_{14})\in\mathcal O_K^{14}$, and fix the last $12$ coordinates at $x_3=\tilde x^{(0)}_3,\dots,x_{14}=\tilde x^{(0)}_{14}$. Write $\Phi(x_1,x_2):=(F,G)^t\in\mathcal O_K[x_1,x_2]^2$ and $J(x_1,x_2):=\frac{\partial(F,G)}{\partial(x_1,x_2)}$. Take the first two coordinates of this lift, $(x_1^{(0)},x_2^{(0)}):=(\tilde x^{(0)}_1,\tilde x^{(0)}_2)\in\mathcal O_K^2$, as the initial point for Newton's method. Then $J(x_1^{(0)},x_2^{(0)})\in\mathrm{GL}_2(\mathcal O_K)$ and $\Phi(x_1^{(0)},x_2^{(0)})\equiv 0\pmod\pi$. Set $(x_1^{(k+1)},x_2^{(k+1)})^t:=(x_1^{(k)},x_2^{(k)})^t-J(x_1^{(k)},x_2^{(k)})^{-1}\Phi(x_1^{(k)},x_2^{(k)})$. Induction gives $J(x_1^{(k)},x_2^{(k)})\in\mathrm{GL}_2(\mathcal O_K)$, $\Phi(x_1^{(k)},x_2^{(k)})\equiv 0\pmod{\pi^{2^k}}$ and $(x_1^{(k+1)},x_2^{(k+1)})\equiv (x_1^{(k)},x_2^{(k)})\pmod{\pi^{2^k}}$. By completeness of $\mathcal O_K$, the iterates converge to $(x_1^*,x_2^*)\in\mathcal O_K^2$, so $x^*:=(x_1^*,x_2^*,\tilde x^{(0)}_3,\dots,\tilde x^{(0)}_{14})\in\mathcal O_K^{14}$ is the required zero. $\square$

\Needspace{6\baselineskip}
\Heading{3 Nonsingular common zeros over finite fields}

In this section we give a self-contained proof of the following main theorem over finite fields.

\Needspace{10\baselineskip}\textbf{Theorem 3.1} (Nonsingular common zeros over finite fields). Let $\mathbb F_q$ be a finite field of characteristic $p\ge 5$ and cardinality $q\ge 7$. Let $f,g\in\mathbb F_q[x_1,\dots,x_m]$ be a cubic form and a quadratic form, respectively, satisfying $m=o(f,g)$ and condition $(\star)$:
\[
h(g)\ge 3,\qquad h(f-lg)\ge 4\quad(\forall\,l\in(\mathbb F_q^m)^*),\qquad h(f,g)\ge 6.
\]
Then $(f,g)$ has a nonsingular $\mathbb F_q$-zero $e\in\mathbb F_q^m\setminus\{0\}$, that is, $f(e)=g(e)=0$ and the gradients $\nabla f(e),\nabla g(e)$ are linearly independent.

Before proving the auxiliary lemmas, we derive two basic dimension bounds for Theorem~3.1 directly from $(\star)$. This allows Theorem~3.1 to be quoted on its own.
\entry{1.5}{\textbullet}{\textbf{$m\ge 7$}. We have $m=o(f,g)\ge h(f,g)\ge 6>3+2$, and the common zero set of the homogeneous system $(f,g)$ contains the origin. By Warning's lower bound (Warning \hyperlink{ref17}{[17]}, see also Schmidt \hyperlink{ref13}{[13, Theorem 1E, p. 137]} and Zahid \hyperlink{ref19}{[19, author's manuscript v1, p.~11, Lemma 5]}), the number of common affine zeros in $\mathbb F_q^m$ satisfies $N(f,g)\ge q^{m-5}\ge q>1$. Thus there is a nonzero common zero $e_0\in\mathbb F_q^m\setminus\{0\}$. On the one-dimensional subspace $W_0=\mathbb F_q e_0$ we have $f|_{W_0}\equiv 0,\ g|_{W_0}\equiv 0$, whence $6\le h(f,g)\le\operatorname{codim}(W_0)=m-1$ and therefore $m\ge 7$.}
\entry{1.5}{\textbullet}{\textbf{$\operatorname{rank}(g)\ge 4$}. Write $b:=\operatorname{rank}(g)$. Since $b=o(g)\ge h(g)\ge 3$, the nondegenerate part of $g$ is a homogeneous quadratic form in $b\ge 3$ variables whose zero set contains the origin. As $b\ge 3>2$, Warning's theorem gives a nonzero isotropic vector $v$ in the nondegenerate subspace. Thus $g$ vanishes identically on the subspace of codimension $b-1$ given by $\ker(g)\oplus\mathbb F_q v$. Hence $3\le h(g)\le b-1$, so $\operatorname{rank}(g)\ge 4$.}

We prove Theorem 3.1 by treating the cases $b=\operatorname{rank}(g)=4$ and $b\ge 5$ separately. We first establish the algebraic lemmas and point counts for curves of low genus that we shall need.

\Subheading{3.1 A divisibility lemma, point counts for curves of low genus, and hyperplane avoidance for cubic forms}

We repeatedly use the Schwartz--Zippel bound for the number of affine zeros of a polynomial (Schmidt \hyperlink{ref13}{[13, Lemma 3A, p. 147]}, see also Zahid \hyperlink{ref19}{[19, author's manuscript v1, p.~11, Lemma 6]}). If $P\in\mathbb F_q[x_1,\dots,x_s]$ is a nonzero polynomial of total degree $d\ge 1$, then the number of zeros of $P$ in $\mathbb F_q^s$ is at most $d q^{s-1}$. In particular, if $d<q$, there exists $a\in\mathbb F_q^s$ such that $P(a)\ne 0$.

\Needspace{4\baselineskip}\textbf{Lemma 3.2} (Divisibility by a quadratic form of rank $\ge 3$). Let $q\ge 5$ be an odd prime power, let $g(z_1,\dots,z_r)\in\mathbb F_q[z]$ be a nondegenerate quadratic form of rank $r\ge 3$, and let $P(y_1,\dots,y_s,z_1,\dots,z_r)\in\mathbb F_q[y,z]$ be a homogeneous polynomial of degree $d\in\{2,3\}$. Assume that $q>2d$ (for $d=2$ this means $q\ge 5$, and for $d=3$ it means $q\ge 7$). If the conditions $g(z)=0,\ z\ne 0$ on $(y,z)\in\mathbb F_q^{s+r}$ always imply $P(y,z)=0$, then in $\mathbb F_q[y,z]$ we have $g(z)\mid P(y,z)$.

\textbf{Proof.} Since $r\ge 3$ and $q$ is odd, $g$ is isotropic over $\mathbb F_q^r$. After a change of basis we may write $g(z)=z_1z_2+q_0(z')$, where $z'=(z_3,\dots,z_r)$ and $q_0\not\equiv 0$. In $P$, repeatedly substituting $z_1z_2=g(z)-q_0(z')$ eliminates all mixed terms containing $z_1z_2$ and gives
\[
P(y,z) = Q(y,z)g(z) + R_0(y,z') + \sum_{j=1}^d z_1^j A_j(y,z') + \sum_{k=1}^d z_2^k B_k(y,z'),
\]
where $R_0,A_j,B_k\in\mathbb F_q[y,z']$ are homogeneous of degrees $d,\ d-j,\ d-k$, respectively. Substituting $z_2=1,\ z_1=-q_0(z')$ (so that for every $(y,z')\in\mathbb F_q^{s+r-2}$ we have $g(z)=0,\ z\ne 0$), we obtain the following polynomial of total degree $\le 2d<q$:
\[
\sum_{k=1}^d B_k(y,z') + R_0(y,z') + \sum_{j=1}^d (-1)^j q_0(z')^j A_j(y,z')
\]
It vanishes at every point of $\mathbb F_q^{s+r-2}$ and hence is identically zero by Schmidt \hyperlink{ref13}{[13, Lemma 3A]}. Its terms have distinct homogeneous degrees in $(y,z')$, ranging over $0,1,\dots,2d$. Consequently all the $B_k,R_0$ and $q_0(z')^j A_j$ vanish identically. Since $q_0\not\equiv 0$ and $\mathbb F_q[y,z']$ is an integral domain, we have $A_j\equiv 0$ for all indices, and hence $g(z)\mid P(y,z)$. $\square$

\Needspace{4\baselineskip}\textbf{Lemma 3.3} (Lower bounds for the number of nonsingular affine points on curves of low genus).
\entry{1.5}{1.}{\textbf{Smooth affine conics} (odd prime powers $q\ge 3$). Let $A,B,C,D\in\mathbb F_q$ satisfy $AB\ne 0$ and $C^2-4BD\ne 0$. Then the curve $Ax^2+By^2+Cy+D=0$ in $\mathbb F_q^2$ has exactly $q-\chi(-AB)\ge q-1$ nonsingular points, where $\chi$ is the quadratic character on $\mathbb F_q^\times$.}
\entry{1.5}{2.}{\textbf{Absolutely irreducible projective plane cubics} (prime powers $q\ge 5$). Let $C\subset\mathbb P^2_{\mathbb F_q}$ be an absolutely irreducible plane cubic over $\mathbb F_q$. The number of its nonsingular $\mathbb F_q$-rational projective points is at least $q+1-\lfloor 2\sqrt q\rfloor$. For $q\ge 5$ this bound is $\ge 2$, and for $q\ge 7$ it is $\ge 3$.}
\entry{1.5}{3.}{\textbf{Weierstrass cubics} (odd prime powers $q\ge 5$). Let $P_3(t)=a_3 t^3+a_2 t^2+a_1 t+a_0\in\mathbb F_q[t]$ satisfy $a_3\ne 0$. The curve $Y^2=P_3(t)$ in $\mathbb F_q^2$ has at least $q-\lfloor 2\sqrt q\rfloor$ nonsingular affine points, at which $Y\ne 0$ or $P_3'(t)\ne 0$. For $q\ge 5$ the bound is $\ge 1$, and for $q\ge 7$ it is $\ge 2$.}
\entry{1.5}{4.}{\textbf{Quartic hyperelliptic curves with square leading coefficient} (odd prime powers $q\ge 7$). Let $P_4(t)=a^2 t^4+b t^3+c t^2+d t+e\in\mathbb F_q[t]$ with $a\in\mathbb F_q^\times$. The curve $Y^2=P_4(t)$ in $\mathbb F_q^2$ has at least $q-1-\lfloor 2\sqrt q\rfloor\ge 1$ nonsingular affine points, at which $Y\ne 0$ or $P_4'(t)\ne 0$.}

\textbf{Proof.} (1) Completing the square by setting $\tilde y:=y+\frac{C}{2B}$ gives $Ax^2+B\tilde y^2=E$, where $E=\frac{C^2-4BD}{4B}\ne 0$. The projective closure is smooth and has an $\mathbb F_q$-point by Warning's theorem. It is therefore isomorphic to $\mathbb P^1_{\mathbb F_q}$ and has $q+1$ points over $\mathbb F_q$. Of these, $1+\chi(-AB)\in\{0,2\}$ lie on the line at infinity. The remaining $q-\chi(-AB)\ge q-1$ affine points all satisfy $(2Ax,2B\tilde y)\ne(0,0)$.

(2) If $C$ is smooth, then $C$ is a smooth geometrically irreducible projective curve over $\mathbb F_q$ of genus $1$. The Hasse--Weil theorem for smooth curves of genus $1$ (Weil \hyperlink{ref18}{[18]}) gives $\#C(\mathbb F_q)\ge q+1-\lfloor 2\sqrt q\rfloor$ without requiring a rational point in advance, and every point is nonsingular. Alternatively, $C$ is a principal homogeneous space under its Jacobian, a geometrically connected algebraic group. Lang's theorem \hyperlink{ref10}{[10]} gives $C(\mathbb F_q)\ne\emptyset$, so the curve is isomorphic to an elliptic curve and Hasse's theorem \hyperlink{ref9}{[9]} applies. If $C$ is singular, then, since a plane cubic has arithmetic genus $1$, $C$ has exactly one singular point over $\overline{\mathbb F}_q$. Frobenius fixes this point, so it is $\mathbb F_q$-rational. The normalization $\mathbb P^1\to C$ shows that the number of nonsingular $\mathbb F_q$-points is $q$ for a cusp, $q-1$ for a split node, and $q+1$ for a nonsplit node. For every $q\ge 5$ we have $\lfloor 2\sqrt q\rfloor\ge 4>2$, so $q-1\ge q+1-\lfloor 2\sqrt q\rfloor$.

(3) If $P_3$ has no repeated root over $\overline{\mathbb F}_q$, the projective closure has the explicit $\mathbb F_q$-rational point $[0:1:0]$ at infinity and is therefore an elliptic curve. By Hasse's theorem \hyperlink{ref9}{[9]}, the number of nonsingular affine points is $\ge(q+1-\lfloor 2\sqrt q\rfloor)-1=q-\lfloor 2\sqrt q\rfloor$. Suppose $P_3(t)=a_3(t-r_1)^2(t-r_2)$, where $r_1\ne r_2$ and the two roots lie in $\mathbb F_q$ because their multiplicities differ. For every choice satisfying $t:=r_2+s^2/a_3\ne r_1$ with $s\in\mathbb F_q$ (at least $q-2$ choices), take $Y:=(t-r_1)s$. The resulting points are distinct since $s=Y/(t-r_1)$, and they satisfy $s\ne 0\Rightarrow Y\ne 0$ and $s=0\Rightarrow P_3'(r_2)=a_3(r_2-r_1)^2\ne 0$. This gives $\ge q-2\ge q-\lfloor 2\sqrt q\rfloor$ nonsingular points. If $P_3(t)=a_3(t-r_1)^3$ with $r_1\in\mathbb F_q$, then for $u\in\mathbb F_q^\times$ take $t:=r_1+a_3 u^2,\ Y:=a_3^2 u^3\ne 0$. Since $u=Y/(a_3(t-r_1))$, this gives exactly $q-1\ge q-\lfloor 2\sqrt q\rfloor$ distinct nonsingular points.

(4) We consider all root multiplicity patterns of $P_4(t)$ over $\overline{\mathbb F}_q$.
\entry{1.5}{\textbullet}{Suppose $P_4$ has no repeated root. Its smooth projective model has genus $1$. Since the leading coefficient is the square $a^2$, the model in weighted projective space $\mathbb P(1,2,1)$ has exactly two explicit $\mathbb F_q$-rational points $[1:\pm a:0]$ at infinity. It is therefore an elliptic curve. Hasse's theorem \hyperlink{ref9}{[9]} gives an affine point count $\ge (q+1-\lfloor 2\sqrt q\rfloor)-2=q-1-\lfloor 2\sqrt q\rfloor\ge 1$ (for $q=7$ the lower bound is $7-1-5=1$, and for $q\ge 8$ it is $\ge 2$), and all these points are nonsingular.}
\entry{1.5}{\textbullet}{Suppose $P_4$ has a quadruple root or two double roots (conjugate or both in $\mathbb F_q$). Galois invariance and the leading coefficient $a^2$ give $P_4(t)=(aB(t))^2$, where $B\in\mathbb F_q[t]$ is a monic quadratic. For at least $q-2\ge 5$ values of $t\in\mathbb F_q$ we have $B(t)\ne 0$, and taking $Y=aB(t)\ne 0$ gives nonsingular points.}
\entry{1.5}{\textbullet}{Suppose $P_4(t)=a^2(t-r)^2 Q(t)$, where $r\in\mathbb F_q$ and $Q\in\mathbb F_q[t]$ is a monic quadratic with no repeated root and with $Q(r)\ne 0$. By (1), the smooth conic $s^2=Q(t)$ has $\ge q-1$ affine points. Discard at most $2$ points with $t=r$. For the remaining $\ge q-3\ge q-1-\lfloor 2\sqrt q\rfloor$ points set $Y:=a(t-r)s$. The resulting points are distinct since $s=Y/(a(t-r))$, and they satisfy $s\ne 0\Rightarrow Y\ne 0$ and $s=0\Rightarrow P_4'(t)=a^2(t-r)^2 Q'(t)\ne 0$.}
\entry{1.5}{\textbullet}{Suppose $P_4(t)=a^2(t-r_1)^3(t-r_2)$ with $r_1\ne r_2\in\mathbb F_q$. For every $u\in\mathbb F_q\setminus\{0,1,-1\}$ ($q-3$ choices), set $t:=(r_1 u^2-r_2)/(u^2-1)$ and $Y:=a(t-r_1)^2 u\ne 0$. Then $t-r_2=u^2(t-r_1)$. Since $u=Y/(a(t-r_1)^2)$, this gives $q-3\ge q-1-\lfloor 2\sqrt q\rfloor$ nonsingular points. $\square$}

Lewis and Schuur \hyperlink{ref12}{[12, Theorem 3, p.~299]} stated that over a finite field $\mathbb F_q$ with $q\ge 5$, a nondegenerate cubic form of order at least $4$ has a nonsingular zero outside any prescribed hyperplane. For odd prime powers $q\ge 7$ we give a complete argument independent of the proof in \hyperlink{ref12}{[12]}.

\Needspace{4\baselineskip}\textbf{Theorem 3.4} (Hyperplane avoidance for cubic forms). Let $q\ge 7$ be an odd prime power, and let $F(x_1,\dots,x_r)\in\mathbb F_q[x_1,\dots,x_r]$ be a nondegenerate cubic form with $o(F)=r\ge 4$. There exists $a=(a_1,\dots,a_r)\in\mathbb F_q^r$ such that $F(a)=0$, $\nabla F(a)\ne 0$, and $a_1\ne 0$.

\textbf{Proof.} We first show that, over any finite field, a nondegenerate cubic form $F$ with $o(F)=r\ge 4$ has a nonsingular zero (see Zahid \hyperlink{ref19}{[19, author's manuscript v1, p.~14, Lemma 9]}). By Warning's theorem, since the homogeneous cubic vanishes at the origin and $r\ge 4>3$, there is a nontrivial zero $v$. Change basis so that $v=e_1$ and write $F(y)=y_1^2 G_1(y')+y_1 G_2(y')+G_3(y')$. If $G_1\not\equiv 0$, then $\nabla F(e_1)=(0,\nabla G_1)\ne 0$. If $G_1\equiv 0$, it follows from $o(F)=r$ that $G_2\not\equiv 0$. Choose $y'^*$ such that $G_2(y'^*)\ne 0$ and set $y_1^*:=-G_3(y'^*)/G_2(y'^*)$. This gives $\partial_{y_1}F=G_2(y'^*)\ne 0$.

Now write $\delta:=\deg_{x_1}F\in\{1,2,3\}$ (since $o(F)=r$, we have $\delta\ge 1$), and set $x'=(x_2,\dots,x_r)$.
\entry{1.5}{\textbullet}{\textbf{$\delta=1$}. Write $F=x_1 F_2(x')+F_3(x')$ with $F_2\not\equiv 0$. If $F_3\equiv 0$, then $o(F)=r$ gives $\operatorname{rank}(F_2)=o(F_2)=r-1\ge 3$. Choose a nonzero zero of $F_2$, denoted by $x'^*$. Since $F_2$ is nondegenerate and the characteristic is odd, we have $\nabla F_2(x'^*)\ne 0$. Setting $a=(1,x'^*)$ gives $\nabla F(a)=(0,\nabla F_2(x'^*))\ne 0$. If $F_3\not\equiv 0$, then $\deg(F_2 F_3)=5<7\le q$, so we can choose $x'^*$ such that $F_2(x'^*)F_3(x'^*)\ne 0$. Setting $a_1:=-F_3(x'^*)/F_2(x'^*)\ne 0$ gives $\partial_{x_1}F(a)=F_2(x'^*)\ne 0$.}
\entry{1.5}{\textbullet}{\textbf{$\delta=2$}. Write $F=x_1^2 F_1(x')+x_1 F_2(x')+F_3(x')$ with $F_1\not\equiv 0$. Then $e_1=(1,0,\dots,0)$ satisfies $F(e_1)=0$ and $\nabla F(e_1)=(0,\nabla F_1)\ne 0$.}
\entry{1.5}{\textbullet}{\textbf{$\delta=3$}. Choose a nonsingular zero of $F$, denoted by $u$. If $u_1\ne 0$, we are done. Otherwise $u_1=0$. By an invertible linear change involving only $(x_2,\dots,x_r)$, we may arrange that $u=e_2$. Writing $w=(x_3,\dots,x_r)$ ($r-2\ge 2$ variables), we obtain}
\[
F(x_1,x_2,w) = x_2^2 L_1(x_1,w) + x_2 Q_2(x_1,w) + C_3(x_1,w),
\]
\follow{1.1}{where $L_1(x_1,w)=\alpha x_1+L_1'(w)\not\equiv 0$ by $\nabla F(e_2)\ne 0$, and $C_3(1,0)\ne 0$ by $\delta=3$. We consider three exhaustive subcases.}

\follow{1.1}{\textbf{Subcase (a). $L_1'(w)\not\equiv 0$ and $L_1\nmid Q_2$.} Since $L_1'\not\equiv 0$, the affine linear form $L_1(1,w)$ does not divide $Q_2(1,w)$. Hence the restriction of $Q_2(1,w)$ to the affine hyperplane $H_1=\{w:L_1(1,w)=0\}\cong\mathbb F_q^{r-3}$ is nonzero and has degree $\le 2<q$. Choose $w^*\in H_1$ such that $Q_2(1,w^*)\ne 0$ and set $x_2^*:=-C_3(1,w^*)/Q_2(1,w^*)$. Then $F(1,x_2^*,w^*)=0$ and $\partial_{x_2}F=Q_2(1,w^*)\ne 0$.}

\follow{1.1}{\textbf{Subcase (b). $L_1'(w)\not\equiv 0$ and $L_1\mid Q_2$.} Write $Q_2=L_1 M$ with $M$ homogeneous and linear. The invertible change of variables fixing $x_1$ given by $x_2\mapsto x_2-\frac{1}{2}M(x_1,w)$ yields $F(x_1,x_2,w)=L_1(x_1,w)x_2^2+\tilde C_3(x_1,w)$.}

\entry{2.6}{\textbullet}{\emph{Subcase (b1). $L_1\mid\tilde C_3$}. Write $F=L_1(x_1,w)(x_2^2+\tilde Q(x_1,w))$. If $\operatorname{rank}(\tilde Q)\le 1$, then $F$ depends on at most $3$ linear forms, contradicting $o(F)=r\ge 4$. Thus $\operatorname{rank}(\tilde Q)\ge 2$.}
\entry{3.7}{\textbullet}{If $\tilde Q(0,w)\equiv 0$, then $\tilde Q(x_1,w)=x_1(\beta x_1+M'(w))$ with $M'\not\equiv 0$. When $L_1',M'$ are linearly independent, solving $L_1(1,w^*)=1,\ M'(w^*)=-1-\beta$ and taking $x_2^*=1$ gives $\partial_{x_2}F=2\ne 0$. When $L_1'=\kappa M'$ with $\kappa\ne 0$, the equation $L_1(1,w)=0$ rules out at most $1$ value of $M'(w)$, whereas $-x_2^2-\beta$ (for $x_2\in\mathbb F_q^\times$) takes $\frac{q-1}{2}\ge 3$ distinct values. Choosing any admissible value and solving for $w^*$ gives $L_1(1,w^*)\ne 0$ and $\partial_{x_2}F=2L_1(1,w^*)x_2^*\ne 0$.}
\entry{3.7}{\textbullet}{If $\tilde Q(0,w)\not\equiv 0$, choose $v\in\mathbb F_q^{r-2}$ such that $a:=-\tilde Q(0,v)\ne 0$. On the line $w(t)=w_0+tv$, write $-\tilde Q(1,w_0+tv)=at^2+b(w_0)t+c(w_0)$ and denote its discriminant by $D_v(w_0):=b(w_0)^2-4ac(w_0)$, of degree $\le 2$. Splitting off the line spanned by $(0,v)$ orthogonally with respect to $M_{\tilde Q}$ gives $\mathbb F_q^{r-1}=\mathbb F_q(0,v)\oplus (0,v)^\perp$. In these coordinates $-\tilde Q=at^2+\tilde Q_1(\mathbf s)$, so $D_v(w_0)=-4a\tilde Q_1(\mathbf s_0)$, where $\mathbf s_0$ ranges over the affine hyperplane $\{x_1=1\}\cap(0,v)^\perp$. Since $\operatorname{rank}(\tilde Q)\ge 2$, we have $\tilde Q_1\not\equiv 0$ and hence $D_v(w_0)\not\equiv 0$. As $\deg(L_1(1,w_0)D_v(w_0))\le 3<q$, we can choose $w_0$ such that $L_1(1,w_0)D_v(w_0)\ne 0$. By Lemma~3.3(1), the smooth conic $x_2^2=at^2+b(w_0)t+c(w_0)$ has at least $q-1$ affine points. Discard at most $2$ points with $x_2=0$ and at most $2$ points with $L_1(1,w_0+tv)=0$. Indeed, since $L_1(1,w_0)\ne 0$, the equation $L_1(1,w_0)+tL_1'(v)=0$ has at most $1$ root in $t$. This leaves $\ge q-5\ge 2$ points $(x_2^*,t^*)$ satisfying $L_1(1,w_0+t^*v)\ne 0$ and $\partial_{x_2}F=2L_1(1,w_0+t^*v)x_2^*\ne 0$.}

\entry{2.6}{\textbullet}{\emph{Subcase (b2). $L_1\nmid\tilde C_3$}.}
\entry{3.7}{1.}{Suppose there exists $v\in\ker(L_1')\setminus\{0\}$ such that $\tilde C_3(0,v)\ne 0$. Since $L_1'\not\equiv 0$, choose $w_0$ such that $L_1(1,w_0)=1$. On the line $w=w_0+tv$ we have $L_1(1,w_0+tv)=1$, and the equation $F(1,x_2,w_0+tv)=x_2^2+\tilde C_3(1,w_0+tv)=0$ defines a Weierstrass cubic, since the coefficient of $t^3$ is $\tilde C_3(0,v)\ne 0$. Lemma~3.3(3) gives a nonsingular affine point $(x_2^*,t^*)$ at which $\partial_{x_2}F=2x_2^*$ and $\partial_t F=\partial_t\tilde C_3(1,w_0+tv)|_{t=t^*}$ do not both vanish.}
\entry{3.7}{2.}{Otherwise, for every $v\in\ker(L_1')$ we have $\tilde C_3(0,v)=0$. Choose a basis in the $w$-space such that $L_1'(w)=u$ and write $w=(u,z)$ ($z\in\mathbb F_q^{r-3},\ r-3\ge 1$). Then make the \textbf{invertible linear change of variables fixing $x_1$} given by $U:=L_1(x_1,w)=\alpha x_1+u$, with inverse $u=U-\alpha x_1$. In the coordinates $(x_1,x_2,U,z)$ we have $x_1=U=0\iff x_1=u=0$, so the homogeneous cubic form $\tilde C_3(0,0,z)$ vanishes everywhere on $\mathbb F_q^{r-3}$. Since $q\ge 7>3$, we have the polynomial identity $\tilde C_3(0,0,z)\equiv 0$, so there are no pure $z^3$ terms. Collecting terms of like degree in $z$ in the expansion of $\tilde C_3(x_1,U,z)$ gives the following exact normal form, with all mixed terms retained.}
\[
F(x_1,x_2,U,z) = U x_2^2 + \big(U Q_a(z) + x_1 Q_b(z)\big) + \big(U^2 L_1^*(z) + U x_1 L_2^*(z) + x_1^2 L_3^*(z)\big) + C_0(x_1,U),
\]
\follow{3.8500000000000005}{where $Q_a,Q_b$ are homogeneous quadratic forms in $z$, $L_1^*,L_2^*,L_3^*$ are linear forms in $z$, and $C_0$ is a homogeneous cubic form in $(x_1,U)$. Put $c_0:=C_0(1,0)$. The condition $L_1\nmid\tilde C_3$, now written as $U\nmid\tilde C_3$, is equivalent to}
\[
\tilde C_3(x_1,0,z) = x_1 Q_b(z) + x_1^2 L_3^*(z) + c_0 x_1^3 \not\equiv 0. \tag{b2-$\star$}
\]
\follow{3.8500000000000005}{For $\lambda\in\mathbb F_q^\times$, set $x_1=1,\ U=\lambda$ and put $B_\lambda(z):=\lambda^2 L_1^*(z)+\lambda L_2^*(z)+L_3^*(z)$ and $D(\lambda):=C_0(1,\lambda)$ ($\deg D\le 3,\ D(0)=c_0$). Then}
\[
F(1,x_2,\lambda,z) = \lambda x_2^2 + \big(\lambda Q_a(z)+Q_b(z)\big) + B_\lambda(z) + D(\lambda).
\]
\follow{3.8500000000000005}{The pair $(Q_a,Q_b)$ gives rise to three exhaustive cases.}
\entry{5.3500000000000005}{\textbullet}{\emph{Case 1. $Q_a\equiv 0$ and $Q_b\equiv 0$}. If $L_1^*=L_2^*=L_3^*\equiv 0$, then $F$ involves only the three variables $(x_1,x_2,U)$, contradicting $o(F)=r\ge 4$. Thus the coefficients of $B_\lambda(z)$ in the coordinate basis, viewed as polynomials in $\lambda$ of degree $\le 2$, are not all zero. Hence at most $2$ values of $\lambda\in\mathbb F_q^\times$ satisfy $B_\lambda\equiv 0$. Since $|\mathbb F_q^\times|=q-1\ge 6>2$, choose $\lambda\in\mathbb F_q^\times$ such that $B_\lambda(z)\not\equiv 0$. Set $x_2^*=1$ and solve the linear equation $B_\lambda(z^*)=-\lambda-D(\lambda)$ to obtain $\partial_{x_2}F=2\lambda\ne 0$.}
\entry{5.3500000000000005}{\textbullet}{\emph{Case 2. $Q_b\not\equiv 0$}. Choose $v\in\mathbb F_q^{r-3}$ such that $c_0^*:=Q_b(v)\ne 0$, and put $c_1^*:=Q_a(v)$ and $b(\lambda):=B_\lambda(v)$. We first show that there exists $\lambda\in\mathbb F_q^\times$ such that $c_1^*\lambda+c_0^*\ne 0$ and $-\lambda(c_1^*\lambda+c_0^*)\in(\mathbb F_q^\times)^2$. If $c_1^*=0$, then $-\lambda c_0^*$ ranges over $\mathbb F_q^\times$, giving $\frac{q-1}{2}\ge 3$ solutions. If $c_1^*\ne 0$, the conic $Y^2+c_1^*\lambda^2+c_0^*\lambda=0$ satisfies the hypotheses of Lemma~3.3(1), since its discriminant is $(c_0^*)^2\ne 0$. It therefore has $\ge q-1$ affine points. Discarding at most $2$ points with $Y=0$ ensures that $Y\ne 0$ for some solution $(Y,\lambda)$. Fix such a $\lambda$ and write $-\lambda(c_1^*\lambda+c_0^*)=s^2$ with $s\in\mathbb F_q^\times$. Restricting to $z=tv$ gives}
\[
F(1,x_2,\lambda,tv) = \lambda x_2^2 + (c_1^*\lambda+c_0^*)t^2 + b(\lambda)t + D(\lambda) = 0.
\]
\follow{4.95}{Put $\Delta_v(\lambda):=b(\lambda)^2-4(c_1^*\lambda+c_0^*)D(\lambda)$. If $\Delta_v(\lambda)\ne 0$, Lemma~3.3(1) gives $\ge q-1\ge 6$ nonsingular affine points $(x_2^*,t^*)$. If $\Delta_v(\lambda)=0$, the equation reduces to $\lambda x_2^2+(c_1^*\lambda+c_0^*)(t+\frac{b(\lambda)}{2(c_1^*\lambda+c_0^*)})^2=0$. Taking $x_2^*=1,\ t^*=\frac{2s-b(\lambda)}{2(c_1^*\lambda+c_0^*)}$ gives $F(1,x_2^*,\lambda,t^*v)=0$ and $\partial_{x_2}F=2\lambda\ne 0$ directly.}
\entry{5.3500000000000005}{\textbullet}{\emph{Case 3. $Q_b\equiv 0$ and $Q_a\not\equiv 0$}. Suppose $c_1^*:=Q_a(v)\ne 0$. For every such $v\in\mathbb F_q^{r-3}$, restriction to $z=tv$ gives $F(1,x_2,\lambda,tv)=\lambda x_2^2+c_1^*\lambda t^2+b(\lambda)t+D(\lambda)$, where $b(\lambda):=B_\lambda(v)=b_2\lambda^2+b_1\lambda+b_0$ with $b_0=L_3^*(v)$. Define the discriminant in polynomial form, without denominators, by}
\[
\Delta_v(\lambda) := b(\lambda)^2 - 4c_1^*\lambda D(\lambda) \in \mathbb F_q[\lambda],
\]
\follow{4.95}{so that $\deg\Delta_v\le 4$. We claim that there exists $v$ with $Q_a(v)\ne 0$ such that $\Delta_v(\lambda)\not\equiv 0$. Otherwise, whenever $Q_a(v)\ne 0$ holds for a vector $v$, the identity $\Delta_v(\lambda)\equiv 0$ yields, by comparison of the coefficients of $\lambda^0$, $b_0^2=L_3^*(v)^2=0\Rightarrow L_3^*(v)=0$. Substitution shows that $b(\lambda)^2$ contains only terms in $\lambda^{\ge 2}$. Comparing the coefficients of $\lambda^1$ now gives $-4c_1^*c_0=0\Rightarrow c_0=0$. Thus the homogeneous cubic polynomial $Q_a(z)L_3^*(z)$ vanishes everywhere on $\mathbb F_q^{r-3}$. Since $\deg=3<7\le q$, we have $Q_a(z)L_3^*(z)\equiv 0$, which together with $Q_a\not\equiv 0$ forces $L_3^*\equiv 0$. This, together with $Q_b\equiv 0$ and $c_0=0$, contradicts (b2-$\star$). We may therefore impose both $Q_a(v)\ne 0$ and $\Delta_v(\lambda)\not\equiv 0$. Fix such a vector $v$. Since $\deg\Delta_v\le 4<6\le q-1=|\mathbb F_q^\times|$, there exists $\lambda\in\mathbb F_q^\times$ such that $\Delta_v(\lambda)\ne 0$. By Lemma~3.3(1), the smooth conic $\lambda x_2^2+c_1^*\lambda t^2+b(\lambda)t+D(\lambda)=0$ has at least $q-1\ge 6$ nonsingular affine points $(x_2^*,t^*)$, each of which gives a nonsingular zero of $F$ with $x_1=1$.}

\follow{1.1}{\textbf{Subcase (c). $L_1'(w)\equiv 0$, i.e., $L_1(x_1,w)=\alpha x_1$ with $\alpha\in\mathbb F_q^\times$.} Write $Q_2(x_1,w)=Q_2(0,w)+x_1 M(x_1,w)$ with $M$ homogeneous and linear. The change of variables fixing $x_1$ given by $x_2\mapsto x_2-\frac{1}{2\alpha}M(x_1,w)$ yields $F(x_1,x_2,w)=\alpha x_1 x_2^2+x_2 Q_2(0,w)+\tilde C_3(x_1,w)$. At $x_1=1$, completing the square gives}
\[
4\alpha F(1,x_2,w) = \big(2\alpha x_2 + Q_2(0,w)\big)^2 - \Delta(w),\qquad \Delta(w):=Q_2(0,w)^2-4\alpha\tilde C_3(1,w).
\]
\follow{1.1}{We distinguish three cases.}
\entry{2.6}{\textbullet}{Suppose $Q_2(0,w)\equiv 0$ and $\tilde C_3(0,w)\not\equiv 0$. Choose $v$ such that $\tilde C_3(0,v)\ne 0$. Restricting to $w=tv$ gives $4\alpha F(1,x_2,tv)=(2\alpha x_2)^2-D(t)$, where $D(t):=-4\alpha\tilde C_3(1,tv)$ has degree exactly three. By Lemma~3.3(3), choose a nonsingular affine point $(Y^*,t^*)$ and set $x_2^*:=Y^*/(2\alpha)$. Then $\partial_{x_2}F=Y^*$ and $-4\alpha\,\partial_t F(1,x_2^*,tv)|_{t=t^*}=D'(t^*)$ do not both vanish.}
\entry{2.6}{\textbullet}{Suppose $Q_2(0,w)\equiv 0$ and $\tilde C_3(0,w)\equiv 0$. Then $F=x_1(\alpha x_2^2+\tilde Q(x_1,w))$, and $o(F)=r\ge 4$ implies $\operatorname{rank}(\tilde Q)\ge 2$. If $\tilde Q(0,w)\equiv 0$, then $\tilde Q=x_1(\beta x_1+M'(w))$ with $M'\not\equiv 0$. Taking $x_2^*=1$ and solving the linear equation $M'(w^*)=-\alpha-\beta$ gives $\partial_{x_2}F=2\alpha\ne 0$. If $\tilde Q(0,w)\not\equiv 0$, choose $v,w_0$ as in subcase (b1) so that $D_v(w_0)\ne 0$. Lemma~3.3(1) directly gives a nonsingular affine point on $\alpha x_2^2=-\tilde Q(1,w_0+tv)$. Here $x_1=1$ is always nonzero, so there is no need to avoid $x_2=0$.}
\entry{2.6}{\textbullet}{Suppose $Q_2(0,w)\not\equiv 0$. Choose $v$ such that $Q_2(0,v)\ne 0$. Restrict to $w=tv$ and put $A(t):=Q_2(0,tv)=Q_2(0,v)t^2$ and $D(t):=\Delta(tv)=Q_2(0,v)^2 t^4-4\alpha\tilde C_3(1,tv)$, whose leading coefficient is a nonzero square. By Lemma~3.3(4) ($q\ge 7$), the curve $Y^2=D(t)$ has a nonsingular affine point $(Y^*,t^*)$. Set $x_2^*:=(Y^*-A(t^*))/(2\alpha)$. Then $Y^*=2\alpha x_2^*+A(t^*)$ and $F(1,x_2^*,t^*v)=0$. Differentiating the identity $4\alpha F(1,x_2,tv)=(2\alpha x_2+A(t))^2-D(t)$ with respect to $x_2$ and then, with $x_2$ held fixed, with respect to $t$ gives, respectively,}
\[
\partial_{x_2}F(1,x_2^*,t^*v)=Y^*,\qquad
-4\alpha\,\partial_t F(1,x_2^*,tv)\big|_{t=t^*} = D'(t^*)-2Y^*A'(t^*).
\]
\follow{2.2}{If $Y^*\ne 0$, then $\partial_{x_2}F\ne 0$. If $Y^*=0$, the nonsingularity of $(Y^*,t^*)$ implies $D'(t^*)\ne 0$, and substitution into the preceding formula gives $-4\alpha\,\partial_t F=D'(t^*)\ne 0$. In both cases $(1,x_2^*,t^*v)$ is a nonsingular zero of $F$. $\square$}

\textbf{Remark 3.5} (The order threshold at $q=7$ and the limits of plane sections). The lower bound $o(F)\ge 4$ on the order in Theorem~3.4 cannot be relaxed at $q=7$ to allow $o(F)=3$. The smooth ternary cubic form $F(x_1,x_2,x_3)=x_3 x_1^2+2x_2^3-x_3^3\in\mathbb F_7[x_1,x_2,x_3]$ (whose three partial derivatives $2x_1x_3,6x_2^2,x_1^2-3x_3^2$ have no common nonzero solution) satisfies $F(1,0,0)=0$ and $x_2\nmid F$, yet has no zero with $x_2\ne 0$ over $\mathbb F_7$. Indeed, setting $x_2=1,\ x_3=t$ gives $tx_1^2=t^3-2$. Hence for $t\ne 0$ we have $3(tx_1)^2\equiv t+3t^4\pmod 7$. For $t=1,2,3,4,5,6$, the values of $t+3t^4$ are $4,1,1,2,4,2$, respectively. These are all squares in $\mathbb F_7^\times$, a contradiction since $3$ is a nonsquare. This also shows that the quartic curve $Y^2=t+3t^4$, whose leading coefficient is a nonsquare, has in $\mathbb F_7^2$ exactly $1+2\times 6=13=2q-1$ affine points. It illustrates why a nonsquare leading coefficient gives $0$ rational points at infinity instead of $2$. As regards the paper of Lewis and Schuur \hyperlink{ref12}{[12]} (DOI: \href{https://doi.org/10.1515/crll.1973.262-263.293}{10.1515/crll.1973.262-263.293}), the ternary example above bears only on the endpoint $q=7$ of Theorem~2 on p.~295 of the original publication and on case (c) on p.~298 (G\"ottingen \href{https://gdz.sub.uni-goettingen.de/iiif/image/gdz:PPN243919689\_0262\_0263:00000306/full/1300,/0/default.jpg}{GDZ} scan). It does not contradict Theorem~3 on p.~299 of the original publication, which requires order at least $4$. Our proof of Theorem~3.4 for odd $q\ge 7$ is independent of \hyperlink{ref12}{[12]}. Furthermore, over $\mathbb F_7$, put $S(A,B,C):=A^2B+2AB^2+4B^3-C^3$. Cyclically permuting the coordinates gives
\[
T(X,Y,Z) := S(Y,Z,X) = -X^3 + Y^2 Z + 2 Y Z^2 + 4 Z^3 \equiv -X^3 + (Y+Z)^2 Z + 3 Z^3 \pmod 7.
\]
$T$ satisfies all the explicit conditions imposed by Zahid \hyperlink{ref19}{[19, author's manuscript v1, pp.~14--15, Lemma~10, arXiv:1001.1055v1]} on the slice $cX^3+Y^2 u(X,Z)+Yv(X,Z)+w(X,Z)+dZ^3$. Indeed, $c=-1\ne 0,\ d=4\ne 0,\ u(X,Z)=Z$, so $u(X,1)=1\ne 0,\ v(X,Z)=2Z^2,\ w=0$. Moreover, its gradient $\nabla T=(4X^2,\ 2Z(Y+Z),\ Y^2+4YZ+5Z^2)$ vanishes on $\overline{\mathbb F}_7^3$ only at the origin. Hence $T=0$ is smooth and absolutely irreducible. However, after setting $X=1$, we obtain no solution for $Z=0$, and for $Z\ne 0$ we have $((Y+Z)/Z)^2\equiv 4+Z^{-3}\in\{5,3\}\pmod 7$, where both possible values are nonsquares. Thus $T$ has no zero with $X\ne 0$ over $\mathbb F_7$. All three $\mathbb F_7$-rational projective points $[0:1:0],[0:1:1],[0:4:1]$ lie on $X=0$. This observation concerns only the slicing argument for $q=7$ in Lemma~10 on pp.~14--15 of the author's manuscript of \hyperlink{ref19}{[19]} (arXiv:1001.1055v1). It makes no claim about details of the published version that have not been checked or about the main theorem for large fields in that paper. It also explains why at $q=7$ we need the geometric approach of Sections~3.2--3.4.

\Subheading{3.2 The principle of totally isotropic subspaces and the reduction lemma for Step 2}

\Needspace{4\baselineskip}\textbf{Lemma 3.6} (Nonsingularity on totally isotropic subspaces). Suppose $\operatorname{char}(\mathbb F_q)\ne 2$, let $W\subset\mathbb F_q^m$ be a totally isotropic subspace for $g$ ($g|_W\equiv 0$), and put $V_0:=\ker(g)$. If $e\in W\setminus V_0$ is a nonsingular zero of $f|_W$ (i.e., $f(e)=0$ and $\nabla(f|_W)(e)\ne 0$), then $e$ is automatically a nonsingular common zero of $(f,g)$.

\textbf{Proof.} For every $v\in W$ we have $g(e+tv)\equiv 0$. Differentiating with respect to $t$ gives $\nabla g(e)|_W\equiv 0$. Since $e\notin V_0=\ker(g)$, however, we have $\nabla g(e)\ne 0$, whereas $\nabla f(e)|_W=\nabla(f|_W)(e)\ne 0$. Thus $\nabla f(e)$ and $\nabla g(e)$ are linearly independent. $\square$

\Needspace{4\baselineskip}\textbf{Lemma 3.7} (Reduction lemma for Step 2). Let $\mathbb F_q$ be a finite field of characteristic $p\ge 5$ and cardinality $q\ge 7$. Suppose the cubic form $f$ and the quadratic form $g$ can be written in the coordinates $(x_1,x_2,x_3,\dots,x_m)$ as
\[
f(x_1,x_2,x_3,\dots,x_m) = f(x_2,x_3,\dots,x_m),\qquad g(x_1,x_2,x_3,\dots,x_m) = x_1 x_2 + g_2(x_3,\dots,x_m),
\]
and suppose that $h(f)\ge 4$ (so that $o(f)\ge 4$). Then $(f,g)$ has a nonsingular common zero over $\mathbb F_q$.

\textbf{Proof.} Let $V':=\mathbb F_q^{m-1}$ with coordinates $(x_2,\mathbf u)$, where $\mathbf u=(x_3,\dots,x_m)$. Regard $f$ as a cubic form on $V'$ and denote its translation kernel by $K_f:=\ker(f|_{V'})\subset V'$, a linear subspace with $\dim(V'/K_f)=o(f)\ge 4$. Let $H_2:=\{v\in V':x_2(v)=0\}\subset V'$ be the coordinate hyperplane. We distinguish two exhaustive cases according to whether the linear form $x_2$ descends to the quotient $V'/K_f$.
\entry{1.5}{\textbullet}{\textbf{Case (i) ($K_f\not\subset H_2$).} Equivalently, there exists $u_0\in K_f$ such that $x_2(u_0)\ne 0$. On the quotient $V'/K_f$, the induced nondegenerate cubic form $\bar f$ satisfies $o(\bar f)\ge 4$. By the existence of a smooth zero established at the beginning of the proof of Theorem 3.4, $\bar f$ has a nonsingular zero. Any lift $v\in V'$ of this zero satisfies $f(v)=0$ and $\nabla_{V'}f(v)\ne 0$.}
\entry{2.6}{\textbullet}{If $x_2(v)\ne 0$, set $v^*:=v$. Then $x_2(v^*)=x_2(v)\ne 0$, $f(v^*)=0$ and $\nabla_{V'}f(v^*)\ne 0$.}
\entry{2.6}{\textbullet}{If $x_2(v)=0$, set $v^*:=v+u_0$. Since $u_0\in K_f$, translation by this vector preserves both the value and the gradient of $f$. Hence $f(v^*)=f(v)=0$, $\nabla_{V'}f(v^*)=\nabla_{V'}f(v)\ne 0$ and $x_2(v^*)=x_2(v)+x_2(u_0)=x_2(u_0)\ne 0$.}
\entry{1.5}{\textbullet}{\textbf{Case (ii) ($K_f\subset H_2$).} Equivalently, for every $u\in K_f$ we have $x_2(u)=0$. The linear form $x_2:V'\to\mathbb F_q$ then descends to the quotient $V'/K_f$, inducing a well-defined nonzero linear form $\bar x_2:V'/K_f\to\mathbb F_q$. Choose a basis of $V'/K_f$ (of dimension $r:=o(f)\ge 4$) with first coordinate function $\bar x_2$. Applying Theorem 3.4 to the nondegenerate cubic form $\bar f$ (since $q\ge 7$), we obtain $\bar v^*\in V'/K_f$ satisfying $\bar f(\bar v^*)=0$, $\nabla\bar f(\bar v^*)\ne 0$ and $\bar x_2(\bar v^*)\ne 0$. For $\bar v^*$, choose any representative $v^*\in V'$. Then $x_2(v^*)=\bar x_2(\bar v^*)\ne 0$, $f(v^*)=0$ and $\nabla_{V'}f(v^*)\ne 0$.}

In both cases we obtain $v^*=(x_2^*,\mathbf u^*)\in V'$ satisfying $x_2^*\ne 0,\ f(v^*)=0,\ \nabla_{V'}f(v^*)\ne 0$. Set $x_1^*:=-(x_2^*)^{-1}g_2(\mathbf u^*)$ and $P:=(x_1^*,x_2^*,\mathbf u^*)\in\mathbb F_q^m\setminus\{0\}$. Then $f(P)=g(P)=0$. Moreover, $\nabla f(P)=(0,\ \nabla_{V'}f(v^*))$ is nonzero, whereas $\nabla g(P)=(x_2^*,\ x_1^*,\ \nabla g_2(\mathbf u^*))$ has first component $x_2^*\ne 0$. Hence $\nabla f(P)$ and $\nabla g(P)$ are linearly independent, so $P$ is a nonsingular common zero of $(f,g)$. $\square$

\Subheading{3.3 First branch ($\operatorname{rank}(g)=4$)}

\Needspace{4\baselineskip}\textbf{Proposition 3.8} (The case $\operatorname{rank}(g)=4$). Under the hypotheses of Theorem 3.1, if $\operatorname{rank}(g)=4$, then $(f,g)$ has a nonsingular common zero over $\mathbb F_q$.

\textbf{Proof.} Since $h(g)\ge 3$ and $\operatorname{rank}(g)=4$, the Witt index satisfies $w(g)=4-h(g)\le 1$. Every nondegenerate quadratic form in $4$ variables over a finite field is isotropic, so $w(g)=1,\ h(g)=3$. Thus $g$ is an elliptic quadratic form of rank $4$. Choose a basis in which $g(y,z)=z_1z_2+z_3^2-\varepsilon z_4^2$ with $\varepsilon\in\mathbb F_q^\times\setminus(\mathbb F_q^\times)^2$, where $y=(y_1,\dots,y_a)$ are coordinates on $V_0:=\ker(g)$ and $a=m-4\ge 3$ (since $m\ge 7$). Write $Q_2(\mathbb F_q):=\{z\in\mathbb F_q^4\setminus\{0\}:g(z)=0\}$. For each $v\in Q_2(\mathbb F_q)$, set $W_v:=V_0\oplus\mathbb F_q v$. Then $g|_{W_v}\equiv 0$ and $\operatorname{codim}(W_v)=3$. The restriction inequality of Section 2.1 and $(\star)$ give $h(f|_{W_v})\ge h(f,g)-3\ge 3$.

\entry{1.5}{\textbullet}{\textbf{Case 1.} There exists $v\in Q_2(\mathbb F_q)$ such that $o(f|_{W_v})\ge 4$. Write $K_v:=\ker(f|_{W_v})\subset W_v$.}
\entry{2.6}{\textbullet}{If $K_v\not\subset V_0$, choose $u_0\in K_v\setminus V_0$. Since $o(f|_{W_v})\ge 4$, we may also choose, as in Case (i) of Lemma 3.7, a nonsingular zero of $f|_{W_v}$, say $u\in W_v$. If $u\notin V_0$, set $e:=u$. If $u\in V_0$, set $e:=u+u_0\notin V_0$. By Lemma 3.6, $e$ is a nonsingular common zero of $(f,g)$.}
\entry{2.6}{\textbullet}{Suppose that $K_v\subset V_0$. Since $V_0\subset W_v$ is a hyperplane, the coordinate in the direction of $v$, denoted by $t$ and vanishing on $V_0$, descends to a well-defined nonzero linear form on $W_v/K_v$. Applying Theorem 3.4 to the nondegenerate cubic form $\bar f$ on the quotient (with $o(\bar f)\ge 4$ and $q\ge 7$), we obtain a nonsingular zero with $t\ne 0$. By Lemma 3.6, any lift $e\in W_v\setminus V_0$ of this zero is a nonsingular common zero of $(f,g)$.}

\entry{1.5}{\textbullet}{\textbf{Case 2.} For every $v\in Q_2(\mathbb F_q)$ we have $o(f|_{W_v})=3$ (since $o(f|_{W_v})\ge h(f|_{W_v})\ge 3$). In this case, for each $v\in Q_2(\mathbb F_q)$ the induced form $\bar f_v$ on the three-dimensional quotient $W_v/K_v$ satisfies $h(\bar f_v)=h(f|_{W_v})\ge 3$. Thus $\bar f_v$ is anisotropic, since otherwise the line spanned by a nontrivial zero would give $h(\bar f_v)\le 2$. Set $U:=\ker(f|_{V_0})$ and $r_0:=o(f|_{V_0})=\dim(V_0/U)$.}
\entry{2.6}{1.}{\textbf{Eliminating $U$.} For any $v\in Q_2(\mathbb F_q)$ and $u\in U$, the equality $f(u)=f(0+u)=f(0)=0$ and the anisotropy of $\bar f_v$ on $W_v/K_v$ imply that $u\in K_v$. Thus $U\subset V_0\cap K_v$. The reverse inclusion $V_0\cap K_v\subset\ker(f|_{V_0})=U$ is immediate, so $U=V_0\cap K_v$ for every $v\in Q_2(\mathbb F_q)$. Consequently, $V_0/U\hookrightarrow W_v/K_v$ and hence $r_0\le 3$. Moreover, since $U\subset K_v$, for any $\mathbf u\in U$ and $v\in Q_2(\mathbb F_q)$ we have $D_{\mathbf u}f(y,v)=0$ for all $y\in V_0$. As $D_{\mathbf u}f(y,z)$ is a homogeneous polynomial of degree $2$, Lemma 3.2 (with $d=2,\ r=4\ge 3,\ q\ge 5$) gives a constant $c(\mathbf u)\in\mathbb F_q$ such that $D_{\mathbf u}f(y,z)=c(\mathbf u)g(z)$. Extend a basis of $U$, say $\{\mathbf u_1,\dots,\mathbf u_s\}$, to a basis of $V_0$, say $\{\mathbf u_1,\dots,\mathbf u_s,\mathbf u_{s+1},\dots,\mathbf u_a\}$. Denote the corresponding dual coordinate forms by $y_1,\dots,y_a$, extending them by zero on the $z$-summand. Define the linear form $l_0(y,z):=\sum_{j=1}^s c(\mathbf u_j)y_j\in V^*$ and the equivalent form $\tilde f:=f-l_0 g$. Since $g(z)$ is independent of $y_j$, for each $1\le j\le s$ we have}
\[
D_{\mathbf u_j}\tilde f = \frac{\partial\tilde f}{\partial y_j} = \frac{\partial f}{\partial y_j} - c(\mathbf u_j)g(z) \equiv 0.
\]
\follow{2.75}{Since $p\ge 5>3=\deg\tilde f$, we have $\mathbf u_j\in\ker(\tilde f)\cap\ker(g)$ for $1\le j\le s$. The minimality of $m=o(f,g)$ (Section 2.1) implies $s=0$, that is, $U=\{0\}$, and hence $a=r_0\le 3$.}
\entry{2.6}{2.}{\textbf{Deriving a contradiction.} Combining $a=m-4\ge 3$ and $a\le 3$ gives $a=r_0=3$, and $f|_{V_0}=N_3(y_1,y_2,y_3)$ is an anisotropic cubic form in $3$ variables. Since $p\ge 5>3$, the three partial derivatives $\partial_1 N_3,\partial_2 N_3,\partial_3 N_3$ are linearly independent. To see this, suppose that $\sum_{i=1}^3 c_i\partial_i N_3\equiv 0$ with $c\ne 0$, so that Euler's identity would give $3N_3(c)=\sum c_i\partial_i N_3(c)=0$, contradicting the anisotropy of $N_3$. For each $v\in Q_2(\mathbb F_q)$, it follows from $V_0\cap K_v=U=\{0\}$ and $\dim(W_v)=4,\ \dim(W_v/K_v)=3$ that $W_v=V_0\oplus K_v$. Hence there is a unique $\alpha(v)=(\alpha_1(v),\alpha_2(v),\alpha_3(v))\in\mathbb F_q^3$ such that $v-\alpha(v)\in K_v$, so for all $(y,t)$ we have $f(y,tv)=N_3(y+t\alpha(v))$. Comparing the coefficients of $t^1$ gives}
\[
\sum_{j=1}^4 v_j\frac{\partial f}{\partial z_j}(y,0) = \sum_{i=1}^3\alpha_i(v)\frac{\partial N_3}{\partial y_i}(y) \qquad (\forall\,v\in Q_2(\mathbb F_q)).
\]
\follow{2.75}{From $Q_2(\mathbb F_q)$, choose the basis of $\mathbb F_q^4$ given by $v^{(1)}=(1,0,0,0),\ v^{(2)}=(0,1,0,0),\ v^{(3)}=(-1,1,1,0),\ v^{(4)}=(\varepsilon,1,0,1)$. Let the linear forms $L_1(z),L_2(z),L_3(z)$ be uniquely determined by $L_i(v^{(k)})=\alpha_i(v^{(k)})$. Since the left-hand side of the displayed identity is linear in $v$, for every $v\in\mathbb F_q^4$ we have $\sum_{j=1}^4 v_j\partial_{z_j}f(y,0)=\sum_{i=1}^3 L_i(v)\partial_i N_3(y)$. Comparing this with the displayed identity and using the linear independence of $\{\partial_i N_3\}$, we obtain $\alpha_i(v)=L_i(v)$ ($\forall\,v\in Q_2(\mathbb F_q)$). Thus the cubic form $\Delta(y,z):=f(y,z)-N_3(y_1+L_1(z),y_2+L_2(z),y_3+L_3(z))$ vanishes on all of $V_0\times Q_2(\mathbb F_q)$. By Lemma 3.2 (with $d=3,\ r=4\ge 3,\ q\ge 7$), we have $g(z)\mid\Delta(y,z)$, so there exists a linear form $L$ such that $f-Lg=N_3(y_1+L_1(z),y_2+L_2(z),y_3+L_3(z))$. This gives $h(f-Lg)\le 3<4$, contradicting $(\star)$. $\square$}

\Subheading{3.4 Second branch ($\operatorname{rank}(g)\ge 5$) and cubic sections by affine isotropic planes}

\Needspace{4\baselineskip}\textbf{Proposition 3.9} (Step 1, Step 2 and the resolution of the general case $f_2\ne\lambda g_2$). Under the hypotheses of Theorem 3.1, suppose that $b:=\operatorname{rank}(g)\ge 5$. Then either $(f,g)$ already has a nonsingular common zero over $\mathbb F_q$, or $(f,g)$ can be reduced by equivalence transformations and, if necessary, multiplication of $f$ by a nonzero scalar to the following residual normal form
\[
\tilde f(x_1,x_2,\mathbf u) = x_1^2 x_2 + f_3(x_2,\mathbf u),\qquad g(x_1,x_2,\mathbf u) = x_1 x_2 + g_2(\mathbf u), \tag{$\dagger$}
\]
where $\mathbf u=(x_3,\dots,x_m)\in\mathbb F_q^{m-2}$. The system still satisfies $(\star)$, $m=o(\tilde f,g)\ge 7$, $r:=\operatorname{rank}(g_2)=b-2\ge 3$, $h(g_2)=h(g)-1\ge 2$ and $s:=\dim\ker(g_2)=m-2-r$ (with $s+r=m-2\ge 5$).

\textbf{Proof.} 1. \textbf{Step 1 (Constructing a zero with $\nabla g(e_1)\ne 0$).} Choose a basis in which $g(y,z)=g(z_1,\dots,z_b)$ is nondegenerate as a form in the z-variables, and set $a:=m-b\ge 0$. The homogeneous system $(f,g)$ has the origin as a zero, so its zero set is nonempty, and the sum of the degrees is $\delta=3+2=5<7\le m=a+b$. By Warning's lower bound (Warning \hyperlink{ref17}{[17]}, see also Schmidt \hyperlink{ref13}{[13, Theorem 1E, p. 137]} and Zahid \hyperlink{ref19}{[19, author's manuscript v1, p.~11, Lemma 5]}), the number of common affine zeros satisfies $N(f,g)\ge q^{a+b-5}\ge q^a$ (since $b\ge 5$). Suppose that every common zero satisfies $z=0$. As $\{z=0\}$ contains exactly $q^a$ points, we have $f(y,0)=0$ for every $y\in\mathbb F_q^a$. Since $q\ge 7>3=\deg f$, Schmidt \hyperlink{ref13}{[13, Lemma 3A]} gives the polynomial identity $f(y,0)\equiv 0$ (if $a=0$, then $N(f,g)=1<q^{m-5}$ gives an immediate contradiction). Thus $f$ and $g$ both vanish identically on the subspace of codimension $b$ given by $\{z=0\}$, so $b\ge h(f,g)\ge 6$. Substitution into Warning's lower bound gives $N(f,g)\ge q^{a+b-5}\ge q^{a+1}>q^a$, a contradiction. Hence there exists a common zero $e_1=(y^{(1)},z^{(1)})$ with $z^{(1)}\ne 0$. The nondegeneracy of $g(z)$ and the assumption $\operatorname{char}(\mathbb F_q)\ne 2$ imply $\nabla g(e_1)\ne 0$.

\entry{1.5}{2.}{\textbf{Normalization and Step 2.} If $e_1$ is already nonsingular, we are done. Otherwise change the basis so that $e_1=(1,0,\dots,0)$ and write $f=x_1^2 f_1(x')+x_1\hat f_2(x')+\hat f_3(x')$ and $g=x_1 g_1(x')+\hat g_2(x')$, where $x'=(x_2,\dots,x_m),\ g_1\not\equiv 0$. The linear dependence of $\nabla f(e_1),\nabla g(e_1)$ implies $f_1=\lambda_0 g_1$. Substituting $f-\lambda_0 x_1 g$ for $f$ eliminates the $x_1^2$ term. Next change the basis in $x'$ so that $g_1(x')=x_2$, write $\hat g_2(x_2,\mathbf u)=x_2(\mu x_2+L_0(\mathbf u))+g_2(\mathbf u)$ and make the invertible substitution $x_1\mapsto x_1-\mu x_2-L_0(\mathbf u)$ to obtain $g=x_1x_2+g_2(\mathbf u)$. Here $r=\operatorname{rank}(g_2)=b-2\ge 3$, and the relation between the Witt indices, $w(g)=w(g_2)+1$, gives $h(g_2)=h(g)-1\ge 2$. Finally, in $f$ write the coefficient of $x_1$ as $x_2 l_2(x_2,\mathbf u)+f_2(\mathbf u)$ and subtract $l_2(x_2,\mathbf u)g$ from the cubic form. This gives the equivalent system}
\[
f(x_1,x_2,\mathbf u) = x_1 f_2(\mathbf u) + f_3(x_2,\mathbf u),\qquad g(x_1,x_2,\mathbf u) = x_1 x_2 + g_2(\mathbf u).
\]
\follow{1.6500000000000001}{If $f_2\equiv 0$, then since $(\star)$ gives $h(f)\ge 4$, \textbf{Lemma 3.7} immediately yields a nonsingular common zero of $(f,g)$.}

\entry{1.5}{3.}{\textbf{Step 3 (The general case in which $f_2\not\equiv 0$ and for every $\lambda\in\mathbb F_q$ we have $f_2\ne\lambda g_2$).} Split the coordinates $\mathbf u$ according to the direct sum of $\ker(g_2)$ and a nondegenerate summand of rank $r\ge 3$, writing the resulting coordinates as $(\mathbf y,\mathbf z)$ so that $g_2(\mathbf u)=g_2(\mathbf z)$. Since $g_2\nmid f_2$, Lemma 3.2 (with $d=2,\ r\ge 3,\ q\ge 5$) gives $a=(\mathbf y^*,\mathbf z^*)\in\mathbb F_q^{m-2}$ such that $g_2(\mathbf z^*)=0,\ \mathbf z^*\ne 0$ (hence $a\ne 0$ and $\nabla g_2(a)\ne 0$) and $f_2(a)\ne 0$. Set $x_1^*:=-f_3(0,a)/f_2(a)$ and $P:=(x_1^*,0,a)\in\mathbb F_q^m\setminus\{0\}$. Then $g(P)=f(P)=0$, with $\nabla f(P)=(f_2(a),*,*)$ and $\nabla g(P)=(0,x_1^*,\nabla g_2(a))$. Since $f_2(a)\ne 0$ and $\nabla g_2(a)\ne 0$, the Jacobian has rank $2$, so $P$ is a nonsingular common zero.}

\entry{1.5}{4.}{\textbf{Reduction to $(\dagger)$.} Only the case $f_2=\lambda g_2$ with $\lambda\in\mathbb F_q^\times$ remains. Set $\tilde f:=-\lambda^{-1}(f-\lambda x_1 g)=x_1^2 x_2-\lambda^{-1}f_3(x_2,\mathbf u)$. Relabeling $-\lambda^{-1}f_3$ as $f_3$ gives $(\dagger)$ and preserves $(\star)$, $m=o(\tilde f,g)$ and the set of nonsingular common zeros. $\square$}

In the normal form $(\dagger)$, define the quartic form $\tilde H(x_2,\mathbf u):=x_2 f_3(x_2,\mathbf u)+g_2(\mathbf u)^2$, the cubic form $C_3(\mathbf u):=f_3(0,\mathbf u)$ and the set of smooth isotropic points $Z_{\mathrm{sm}}:=\{\mathbf a\in\mathbb F_q^{m-2}:g_2(\mathbf a)=0,\ \nabla g_2(\mathbf a)\ne 0\}$.

\Needspace{4\baselineskip}\textbf{Lemma 3.10} (Nonsingular lifting criterion for the normal form $(\dagger)$). If $(x_2^*,\mathbf u^*)\in\mathbb F_q^{m-1}$ is a nonsingular zero of $\tilde H$ with $x_2^*\ne 0$, then $\big(-(x_2^*)^{-1}g_2(\mathbf u^*),\ x_2^*,\ \mathbf u^*\big)$ is a nonsingular common zero of $(\tilde f,g)$.

\textbf{Proof.} Set $x_1^*:=-(x_2^*)^{-1}g_2(\mathbf u^*)$. Then $g=0$ and $\tilde f=(x_2^*)^{-1}\tilde H=0$. If $\nabla\tilde f=(2x_1^*x_2^*,(x_1^*)^2+\partial_{x_2}f_3,\nabla_{\mathbf u}f_3)$ and $\nabla g=(x_2^*,x_1^*,\nabla g_2)$ are linearly dependent, comparison of the first components gives $\nabla\tilde f=2x_1^*\nabla g$. Substitution yields $\partial_{x_2}\tilde H=f_3+x_2^*\partial_{x_2}f_3=f_3+x_2^*(x_1^*)^2=\tilde f=0$ and $\nabla_{\mathbf u}\tilde H=x_2^*\nabla_{\mathbf u}f_3+2g_2\nabla g_2=(2x_1^*x_2^*+2g_2)\nabla g_2=0$, contradicting $\nabla\tilde H\ne 0$. $\square$

\Needspace{4\baselineskip}\textbf{Theorem 3.11} (Cubic sections by affine isotropic planes). In the normal form $(\dagger)$ (where we require only $\operatorname{char}(\mathbb F_q)\ge 5$ and $q\ge 5$), suppose that for $g_2$ there exist a two-dimensional totally isotropic subspace $U=\mathrm{span}(b_1,b_2)\subset\mathbb F_q^{m-2}$ and a vector $a_0\in U^\perp$ (with orthogonality taken with respect to the symmetric bilinear form $M_{g_2}$) such that (1) $g_2(a_0)\ne 0$ and (2) for every $u\in U\setminus\{0\}$ we have $C_3(u)\ne 0$. Then $\tilde H$ has a nonsingular zero with $x_2=1$, and consequently $(\tilde f,g)$ has a nonsingular common $\mathbb F_q$-zero.

\textbf{Proof.} For any $k\in\mathbb F_q$, on the affine plane $x_2=1,\ \mathbf u=ka_0+sb_1+tb_2$ we have $g_2(ka_0+sb_1+tb_2)=k^2 g_2(a_0)$, independently of $(s,t)$. Thus $\tilde H$ drops in degree to the plane cubic polynomial
\[
P_k(s,t) := \tilde H(1,ka_0+sb_1+tb_2) = f_3(1,ka_0+sb_1+tb_2) + k^4 g_2(a_0)^2.
\]
Its leading homogeneous part $C_3|_U(s,t)$ of degree three has no zero in $\mathbb F_q^2\setminus\{0\}$. Hence it is irreducible over $\mathbb F_q$ and factors over $\mathbb F_{q^3}$ as $c\prod_{j=0}^2(s+\alpha^{q^j}t)$, where $c=C_3(b_1)\in\mathbb F_q^\times,\ \alpha\in\mathbb F_{q^3}\setminus\mathbb F_q$. Let the minimal polynomial of $\alpha$ over $\mathbb F_q$ be $T^3+c_2T^2+c_1T+c_0$. The relations between roots and coefficients give $\alpha^q+\alpha^{q^2}=-c_2-\alpha$ and $\alpha^q\alpha^{q^2}=\alpha^2+c_2\alpha+c_1$. Thus $\{1,\ \alpha^q+\alpha^{q^2},\ \alpha^q\alpha^{q^2}\}$ is obtained from $\{1,\alpha,\alpha^2\}$ by an invertible triangular matrix with diagonal entries $(1,-1,1)$ and is therefore a basis of $\mathbb F_{q^3}/\mathbb F_q$.

Suppose that for some $k\in\mathbb F_q$, $P_k$ is reducible over $\overline{\mathbb F}_q$. Then $P_k$ has an irreducible linear factor. Normalizing the coefficient of $s$ to $1$ and comparing the leading homogeneous parts of degree three, we see that this factor has the form $L_0=s+\alpha^{q^{j_0}}t+\beta'$, where $j_0\in\{0,1,2\},\ \beta'\in\overline{\mathbb F}_q$. Since $P_k\in\mathbb F_q[s,t]$, applying the Frobenius automorphism $\sigma:x\mapsto x^q$ simultaneously to the slope and the intercept shows that all the elements $\sigma^m(L_0)=s+\alpha^{q^{j_0+m}}t+(\beta')^{q^m}$ ($m=0,1,2$) of the orbit are linear factors of $P_k$. Since $\alpha,\alpha^q,\alpha^{q^2}$ are pairwise distinct, we may cyclically reindex the orbit and denote the linear factor of slope $\alpha$ by $L=s+\alpha t+\beta$, where $\beta\in\overline{\mathbb F}_q$. Then $L,\ \sigma(L),\ \sigma^2(L)$ are pairwise nonassociate and all divide the cubic polynomial $P_k$, so $P_k(s,t)=c\,L\cdot\sigma(L)\cdot\sigma^2(L)$. In particular, the linear factor of slope $\alpha$ that is monic in $s$ is unique in $P_k$. Since $\alpha\in\mathbb F_{q^3}$, the linear factor $\sigma^3(L)=s+\alpha t+\sigma^3(\beta)$ also divides $P_k$ and has slope $\alpha$. Uniqueness gives $\sigma^3(\beta)=\beta$, that is, $\beta\in\mathbb F_{q^3}$. Thus $P_k(s,t)=c\prod_{j=0}^2(s+\alpha^{q^j}t+\beta^{q^j})$. Expanding this product, we find that the coefficients of $(s^2,st,t^2)$ are
\[
\Big(c\operatorname{Tr}(\beta),\ c\operatorname{Tr}\big(\beta(\alpha^q+\alpha^{q^2})\big),\ c\operatorname{Tr}\big(\beta\alpha^q\alpha^{q^2}\big)\Big),
\]
where $\operatorname{Tr}=\operatorname{Tr}_{\mathbb F_{q^3}/\mathbb F_q}$. Since $\mathbb F_{q^3}/\mathbb F_q$ is separable, the trace pairing is nondegenerate, so the map displayed above is an $\mathbb F_q$-linear isomorphism $\mathbb F_{q^3}\xrightarrow{\sim}\mathbb F_q^3$. In $P_k(s,t)$, the coefficients of $(s^2,st,t^2)$ are polynomials in $k$ of degree at most $1$. Hence we may choose, independently of $k$, elements $\beta_0,\beta_1\in\mathbb F_{q^3}$ such that whenever a value of $k$ gives a reducible cubic, the corresponding $\beta$ satisfies $\beta=\beta_0+k\beta_1$. Comparing the constant terms at $(s,t)=(0,0)$ now gives
\[
f_3(1,ka_0)+k^4 g_2(a_0)^2 = c\,N_{\mathbb F_{q^3}/\mathbb F_q}(\beta_0+k\beta_1).
\]
As a polynomial in $k$, the left-hand side has degree exactly $4$ (with leading coefficient $g_2(a_0)^2\ne 0$), whereas the right-hand side has degree at most $3$. Thus there are at most $4$ values of $k\in\mathbb F_q$ for which $P_k$ is reducible. Since $q\ge 5>4$, there exists $k\in\mathbb F_q$ for which $P_k$ is absolutely irreducible.

For this $k$, since $C_3|_U$ is irreducible over $\mathbb F_q$, the projective closure $\overline{\{P_k=0\}}\subset\mathbb P^2_{\mathbb F_q}$ has no $\mathbb F_q$-point on the line at infinity. By Lemma 3.3(2) ($q\ge 5$), it has at least $q+1-\lfloor 2\sqrt q\rfloor\ge 2$ nonsingular projective $\mathbb F_q$-points, all of which lie in the affine chart. Taking any such point $(s^*,t^*)\in\mathbb F_q^2$, we obtain a nonsingular zero $(1,ka_0+s^*b_1+t^*b_2)$ of $\tilde H$. Lemma 3.10 completes the proof. $\square$

\Needspace{4\baselineskip}\textbf{Proposition 3.12} (Resolution of all remaining cases of the normal form $(\dagger)$). Under the hypotheses of Theorem 3.1, suppose that $(\tilde f,g)$ is in the normal form $(\dagger)$ ($m\ge 7,\ r=\operatorname{rank}(g_2)\ge 3,\ s+r=m-2\ge 5,\ q\ge 7$). Then $(\tilde f,g)$ has a nonsingular common $\mathbb F_q$-zero.

\textbf{Proof.} Write $V_0:=\ker(g_2)\subset\mathbb F_q^{m-2}$ ($\dim V_0=s$). The values of $C_3$ on $Z_{\mathrm{sm}}$ and $V_0$ give rise to three exhaustive cases.

\textbf{Case I. There exists $b\in Z_{\mathrm{sm}}$ such that $C_3(b)=0$.} Write $f_3(x_2,\mathbf u)=cx_2^3+x_2^2 L_1(\mathbf u)+x_2 Q_2(\mathbf u)+C_3(\mathbf u)$ and consider the common zero $P_b=(0,0,b)\ne 0$. The gradients there are $\nabla\tilde f(P_b)=(0,Q_2(b),\nabla C_3(b))$ and $\nabla g(P_b)=(0,0,\nabla g_2(b))$. If $Q_2(b)\ne 0$ or $\nabla C_3(b)\nparallel\nabla g_2(b)$, then $P_b$ is already nonsingular. Otherwise, $Q_2(b)=0$ and $\nabla C_3(b)=\lambda_0\nabla g_2(b)$. Since $p\ge 5$, for every $y\in b^\perp$ (with orthogonality taken with respect to $M_{g_2}$) we have $3M_{C_3}(b,b,y)=\nabla C_3(b)\cdot y=0$ and hence $M_{C_3}(b,b,y)=0$. In $\mathbb F_q^{m-2}$, split off a hyperbolic plane containing $b$ as an orthogonal summand, and write $\mathbf u=(z_1,z_2,z')$ so that $b=(1,0,0)$ and $g_2=z_1z_2+q_0(z')$ ($b^\perp=\{z_2=0\}$). The three conditions above ensure that $f_3(x_2,z_1,0,z')$ contains no terms in $z_1^3$ or $z_1^2$. Thus $\tilde H(1,z_1,0,z')=\alpha_2(z')z_1+(f_3(1,0,0,z')+q_0(z')^2)$ ($\deg\alpha_2\le 2$).
\entry{1.5}{\textbullet}{Suppose that $\alpha_2(z')\not\equiv 0$. Since $\deg\alpha_2\le 2<q$, we can choose $z'^*$ such that $\alpha_2(z'^*)\ne 0$ and solve the linear equation for $z_1^*$. Then $\partial_{z_1}\tilde H=\alpha_2(z'^*)\ne 0$, and Lemma 3.10 completes the proof in this case.}
\entry{1.5}{\textbullet}{Suppose that $\alpha_2(z')\equiv 0$. In the homogeneous cubic $f_3(x_2,z_1,0,z')$, the coefficient of the first power of $z_1$ is a homogeneous quadratic form in $(x_2,z')$. Since it vanishes identically at $x_2=1$, it vanishes identically by homogeneity. Thus in $f_3(x_2,z_1,z_2,z')$ every term containing $z_1$ is divisible by $z_2$, so we may write $f_3=\gamma z_1^2 z_2+z_1 z_2 L'(x_2,z_2,z')+\hat f_3(x_2,z_2,z')$. Applying the equivalence transformation $\tilde f_1:=\tilde f-L'(x_2,z_2,z')g$ and setting $\check f_3:=\hat f_3-L' q_0$, we obtain}
\[
\tilde f_1 = x_1^2 x_2 - x_1 x_2 L'(x_2,z_2,z') + \gamma z_1^2 z_2 + \check f_3(x_2,z_2,z'),\qquad g = x_1 x_2 + z_1 z_2 + q_0(z').
\]
\entry{2.6}{\textbullet}{Suppose that $\gamma=0$. Then $\tilde f_1$ is independent of $z_1$. Write $g$ as $z_1 z_2+(x_1 x_2+q_0(z'))$. By $(\star)$ we have $h(\tilde f_1)\ge 4$. Taking $(z_1,z_2)$ in place of $(x_1,x_2)$ in Lemma 3.7, we obtain a nonsingular common zero directly from \textbf{Lemma 3.7}.}
\entry{2.6}{\textbullet}{Suppose that $\gamma\ne 0$. Substituting $x_2=1,\ z_2=-\gamma,\ x_1=-\gamma t,\ z_1=-t$ and $q_0(z')=0$ gives $g\equiv 0$ and $\tilde f_1=\gamma L'(1,-\gamma,z')t+\check f_3(1,-\gamma,z')$. If there exists $z'^*$ such that $q_0(z'^*)=0$ and $L'(1,-\gamma,z'^*)\ne 0$, solving the linear equation for $t^*$ gives $P=(-\gamma t^*,1,-t^*,-\gamma,z'^*)$. In the direction $v_{\mathrm{dir}}=(-\gamma,0,-1,0,0)$ we have $\nabla g(P)\cdot v_{\mathrm{dir}}=0,\ \nabla\tilde f_1(P)\cdot v_{\mathrm{dir}}=\gamma L'(1,-\gamma,z'^*)\ne 0$, and we also have $\partial_{x_1}g(P)=1\ne 0$, so $P$ is nonsingular. Otherwise, $L'(1,-\gamma,z')=0$ whenever $q_0(z')=0$. Taking $z'=0$ gives $L'(x_2,z_2,z')=\delta(z_2+\gamma x_2)+L''(z')$, where $L''(z')=0$ whenever $q_0(z')=0$. We claim that there exists $v\in\mathbb F_q^{m-4}$ such that $q_0(v)=0$ and $\check f_3(0,0,v)\ne 0$. Suppose otherwise. If $\operatorname{rank}(q_0)\ge 3$, then Lemma 3.2 ($d=3,\ q\ge 7$) gives $q_0(z')\mid\check f_3(0,0,z')$. Writing $\check f_3(0,0,z')=M(z')q_0(z')$, we obtain $\tilde f_1-M(z')g\in (x_2,z_2)$, whence $h(\tilde f_1-Mg)\le 2<4$, a contradiction. If $k:=\operatorname{rank}(q_0)\le 2$, impose $x_2=z_2=0$ and set the essential coordinates of $q_0$, of which there are $k$, equal to zero. These conditions define a subspace of codimension $2+k\le 4$. On this subspace $W$, we have $g|_W\equiv 0$, and $\check f_3(0,0,z')|_W$ vanishes at all $\mathbb F_q$-points ($q\ge 7>3$). Thus $\tilde f_1|_W\equiv 0$, giving $h(\tilde f_1,g)\le 4<6$, again a contradiction. Fix such a $v$ (necessarily $v\ne 0$) and any $\alpha\in\mathbb F_q^\times\setminus\{-\gamma\}$, and set $P(t,s):=(\alpha t,1,-t,\alpha,sv)$. Then $g(P(t,s))\equiv 0$ and $L''(sv)=0$. Expanding, we obtain}
\[
\alpha(\alpha+\gamma)\,\tilde f_1(P(t,s)) = \Big(\alpha(\alpha+\gamma)\Big(t-\frac{\delta}{2}\Big)\Big)^2 - P_3(s),
\]
\follow{2.2}{where $P_3(s):=\alpha(\alpha+\gamma)\big(\frac{\delta^2}{4}\alpha(\alpha+\gamma)-\check f_3(1,\alpha,sv)\big)$ has degree exactly three (the coefficient of $s^3$ is $-\alpha(\alpha+\gamma)\check f_3(0,0,v)\ne 0$). By Lemma 3.3(3), choose a nonsingular affine point on $Y^2=P_3(s)$, say $(Y^*,s^*)$, and put $t^*:=\frac{\delta}{2}+\frac{Y^*}{\alpha(\alpha+\gamma)}$. Then $\nabla g(P)\cdot\partial_t P=\nabla g(P)\cdot\partial_s P=0$ and $\partial_{x_1}g(P)=1\ne 0$, while the two expressions $\nabla\tilde f_1(P)\cdot\partial_t P=2Y^*$ and $-\alpha(\alpha+\gamma)\,\nabla\tilde f_1(P)\cdot\partial_s P=P_3'(s^*)$ are not both zero. Hence $P(t^*,s^*)$ is a nonsingular common zero of $(\tilde f_1,g)$.}

\textbf{Case II. For every $b\in Z_{\mathrm{sm}}$ we have $C_3(b)\ne 0$, and either $r\ge 5$ or $r\in\{3,4\}$ with some $b_2\in V_0$ satisfying $C_3(b_2)\ne 0$.}
\entry{1.5}{\textbullet}{Suppose that $r\ge 5$. For $g_2$, decompose the nondegenerate summand of rank $r$ orthogonally into two hyperbolic planes and a summand of rank $r-4\ge 1$. Choose nonzero isotropic vectors $b_1,b_2$, one from each hyperbolic plane. They span a two-dimensional totally isotropic subspace $U=\mathrm{span}(b_1,b_2)$ with $U\setminus\{0\}\subset Z_{\mathrm{sm}}$. In the remaining summand choose $a_0\in U^\perp$ such that $g_2(a_0)\ne 0$.}
\entry{1.5}{\textbullet}{Suppose that $r\in\{3,4\}$ and there exists $b_2\in V_0$ such that $C_3(b_2)\ne 0$. For $g_2$, decompose the nondegenerate summand of rank $r$ orthogonally into a hyperbolic plane and a summand of rank $r-2\ge 1$. Choose a nonzero isotropic vector $b_1$ in the hyperbolic plane. The inequality $g_2(a_0)\ne 0$ holds for some vector $a_0$ in the remaining summand. Fix such a vector. Put $U:=\mathrm{span}(b_1,b_2)$. For any $u=sb_1+tb_2\in U\setminus\{0\}$, if $s\ne 0$, then $u\in Z_{\mathrm{sm}}$ and hence $C_3(u)\ne 0$. If $s=0$, then $C_3(tb_2)=t^3 C_3(b_2)\ne 0$. Moreover, $a_0\in U^\perp$.}

In both cases all the hypotheses of \textbf{Theorem 3.11} hold, giving a nonsingular common zero of $(\tilde f,g)$.

\textbf{Case III. For every $b\in Z_{\mathrm{sm}}$ we have $C_3(b)\ne 0$, the rank satisfies $r\in\{3,4\}$, and for every $b_2\in V_0=\ker(g_2)$ we have $C_3(b_2)=0$.} Since $C_3|_{V_0}$ is a homogeneous cubic form over $\mathbb F_q$ and $q\ge 7>3$, the result of Schmidt \hyperlink{ref13}{[13, Lemma 3A]} implies that $C_3|_{V_0}\equiv 0$ as a polynomial. Consider the linear subspace
\[
W := \big\{(x_1,x_2,\mathbf u)\in\mathbb F_q^m : x_2=0,\ \mathbf u\in\ker(g_2)\big\},
\]
where $x_1\in\mathbb F_q$ is arbitrary. Since $\operatorname{codim}_{\mathbb F_q^{m-2}}(\ker g_2)=r$, we have $\operatorname{codim}_{\mathbb F_q^m}(W)=1+r\le 5$ (as $r\in\{3,4\}$). By the normal form $(\dagger)$ and the identity $C_3|_{\ker g_2}\equiv 0$, on $W$ we have $g(x_1,0,\mathbf u)=g_2(\mathbf u)\equiv 0$ and $\tilde f(x_1,0,\mathbf u)=f_3(0,\mathbf u)=C_3(\mathbf u)\equiv 0$. Thus $h(\tilde f,g)\le\operatorname{codim}_{\mathbb F_q^m}(W)=1+r\le 5$, in direct contradiction to $(\star)$, which requires $h(\tilde f,g)\ge 6$. Hence Case III cannot occur. $\square$

\Subheading{3.5 Completion of the proof of Theorem 3.1}

\Needspace{4\baselineskip}\textbf{Proof of Theorem 3.1.} As shown at the beginning of Section 3, $(\star)$ and $m=o(f,g)$ imply $m\ge 7$ and $\operatorname{rank}(g)\ge 4$. If $\operatorname{rank}(g)=4$, Proposition 3.8 proves the result. If $\operatorname{rank}(g)\ge 5$, Proposition 3.9 either yields a nonsingular common zero or reduces the problem to the normal form $(\dagger)$, in which case Proposition 3.12 completes the proof. $\square$

\Needspace{6\baselineskip}
\clearpage\Heading{4 Proof of the main theorem and limitations at small primes}

\Subheading{4.1 Proof of Theorem 1.1 and Corollary 1.2}

\Needspace{4\baselineskip}\textbf{Proof of Theorem 1.1 and Corollary 1.2.} Let $K$ be a local field whose residue field $\mathbb F_q$ satisfies $\operatorname{char}(\mathbb F_q)\ge 5$ and $q\ge 7$. We assume throughout that the local field is $p$-adic. Let $n\ge 14$ and let $Q,C\in K[X_1,\dots,X_n]$ be homogeneous polynomials of degrees two and three, respectively.

\entry{1.5}{1.}{\textbf{Reduction in dimension and zero forms.} If $n>14$, set $X_{15}=\cdots=X_n=0$ to obtain a pair of forms in $14$ variables, denoted by $(Q_0,C_0)$. Either or both may vanish identically after restriction. Any nontrivial common zero of $(Q_0,C_0)$ in $K^{14}$ extends by zeros to a nontrivial common zero in $K^n$ of $(Q,C)$. We may therefore assume $n=14$. If $Q\equiv 0$, then $14\ge 10$, so the local solubility theorem for cubic forms in $10$ variables (Lewis \hyperlink{ref11}{[11]} and Springer \hyperlink{ref15}{[15]}, see also Dem'yanov \hyperlink{ref5}{[5]} in residue characteristic different from $3$) gives a nontrivial zero of $C$ in $K^{14}$. If $C\equiv 0$, then $14\ge 5$, so the local solubility theorem for quadratic forms in $5$ variables (Hasse \hyperlink{ref8}{[8]}) gives a nontrivial zero of $Q$ in $K^{14}$. Henceforth assume $Q\not\equiv 0,\ C\not\equiv 0$.}

\entry{1.5}{2.}{\textbf{Integral models and the two types of reduction chains.} Multiply the two forms separately by suitable nonzero powers of $\pi$, preserving the common zero set, to obtain $F:=\pi^{e_1}C,\ G:=\pi^{e_2}Q\in\mathcal O_K[X_1,\dots,X_{14}]$. If $(F,G)$ is $\Omega$-bottomless, Theorem~2.4 immediately gives a nontrivial common zero of $(F,G)$ and hence of $(Q,C)$ in $K^{14}$. Otherwise there is no infinite chain of positive-gain reductions starting at $(F,G)$. After finitely many positive-gain reduction steps we can therefore reach an $\Omega$-reduced system $(F^*,G^*)\in\mathcal O_K[X_1,\dots,X_{14}]^2$. By induction on the number of steps, Lemma~2.3(1) shows that $(F,G)$ has a nontrivial common zero in $K^{14}$ if and only if $(F^*,G^*)$ does.}

\entry{1.5}{3.}{\textbf{Reduction modulo $\pi$, passage to essential variables and Hensel lifting.} Let $(f,g)\in\mathbb F_q[X_1,\dots,X_{14}]^2$ be the reduction of $(F^*,G^*)$ modulo $\pi$. By Proposition~2.5(1), $(f,g)$ satisfies $(\star)$. Set $m:=o(f,g)$. By the definition in Section~2.1 there exist $\bar\tau\in\mathrm{GL}_{14}(\mathbb F_q)$ and a linear form $l\in(\mathbb F_q^{14})^*$ such that the equivalent system $(f',g')=((f-lg)_{\bar\tau},\ g_{\bar\tau})$ involves only the first $m$ variables $x_1,\dots,x_m$. The pair $(f',g')$, viewed as a system on $\mathbb F_q^m$, still satisfies $o(f',g')=m$ and $(\star)$. By Theorem~3.1, $(f',g')$ has a nonsingular zero in $\mathbb F_q^m$, say $x'\in\mathbb F_q^m\setminus\{0\}$. Extend it by zeros to $\hat x':=(x',0,\dots,0)\in\mathbb F_q^{14}\setminus\{0\}$ and set $x^{(0)}:=\bar\tau\hat x'\in\mathbb F_q^{14}\setminus\{0\}$. Direct substitution gives $g(x^{(0)})=g'(\hat x')=0$ and $f(x^{(0)})=f'(\hat x')+l(x^{(0)})g(x^{(0)})=0$. Since $g(x^{(0)})=0$, the gradients satisfy}
\[
\binom{\nabla f(x^{(0)})}{\nabla g(x^{(0)})} = \begin{pmatrix} 1 & l(x^{(0)}) \\ 0 & 1 \end{pmatrix}\binom{\nabla f'(\hat x')}{\nabla g'(\hat x')}\bar\tau^{-1},
\]
\follow{1.6500000000000001}{which has rank $2$. Thus $x^{(0)}$ is a nonsingular zero of $(f,g)$ over $\mathbb F_q$. By Proposition~2.5(2) (Hensel's lemma for systems), $x^{(0)}$ lifts to a nontrivial common zero of $(F^*,G^*)$ in $K^{14}$. Reversing the finite sequence of reductions gives a nontrivial common zero of $(Q,C)$ in $K^{14}$. Taking $K=\mathbb Q_p$ (so $q=p$) gives Corollary~1.2. $\square$}

\clearpage
\Subheading{4.2 Precise limits of the argument for $p\in\{2,3,5\}$}

The $(\omega_1,\omega_2)$-minimization results of Section~2 (Theorem~2.4 and Proposition~2.5) hold over \textbf{every} $p$-adic field. The geometric arguments over finite fields in Section~3 face the following limitations in residue characteristics $p\in\{2,3,5\}$. These are limitations of the proof alone and do not imply that the assertion is false at any of these primes.

\entry{1.5}{\textbullet}{\textbf{Residue characteristic $p=2$.} In characteristic $2$ we cannot use polarization with the factor $\frac{1}{2}$ or complete the square for quadratic forms as in Section~3. The geometric arguments there do not apply directly.}
\entry{1.5}{\textbullet}{\textbf{Residue characteristic $p=3$.} As explained in Section~2.1, the translation kernel $\ker(\phi)$ defined by polynomial invariance under translation is a linear subspace in every characteristic. In characteristic $3$, however, the translation kernel of a cubic form can differ from the kernel of directional differentiation $\{u:D_u\phi\equiv 0\}$. For instance, $\phi(x)=x^3$ satisfies $\partial_x\phi\equiv 0$ but $\ker(\phi)=\{0\}$. Thus two arguments cannot be applied directly. In Case~2 of Proposition~3.8 we use $\partial_{y_j}\tilde f\equiv 0$ to eliminate $y_j$ and anisotropy to deduce linear independence of the $\partial_i N_3$. In Case~I of Proposition~3.12 we use polarization with $3M_{C_3}$.}
\entry{1.5}{\textbullet}{\textbf{Residue characteristic $p=5$.} The field $K$ itself has characteristic zero. When the residue field has cardinality $q=5^f$ with $f\ge 2$, Theorem~1.1 covers every such extension. The case $q=5$ lies outside Theorem~1.1 regardless of the ramification index. Two parts of the proof still require $q\ge 7$. \textbf{(i)} The cubic divisibility argument in Lemma~3.2 uses $2d=6<q$. We invoke it in Case~2 of Proposition~3.8 (rank $4$) and in Case~I of Proposition~3.12. In the latter application, when $\operatorname{rank}(q_0)=3$, one can also rule out the case by the codimension bound $2+3=5<6$, but Lemma~3.2 itself cannot simply be extended uniformly to $q=5$. \textbf{(ii)} Theorem~3.4, applied via Lemma~3.7 and Case~1 of Proposition~3.8, uses Lemma~3.3(4). Its lower bound $q-1-\lfloor 2\sqrt q\rfloor$ for the number of affine points on a quartic hyperelliptic curve with square leading coefficient at $q=5$ drops to $0$. Indeed, the smooth curve $Y^2=t^4+2$ has no affine point in $\mathbb F_5^2$, since $t^4+2\in\{2,3\}$ and both values are nonsquares in $\mathbb F_5$. For Theorem~3.4 as a separate statement, the count $q-5$ in subcase (b1) and the inequality $\deg\Delta_v<q-1$ in Case~3 of subcase (b2) would also require further arguments at $q=5$. In our applications, however, $h\ge 3$. This excludes both (b1), where a linear factor gives $h\le 1$, and Step~2 of (b2), where vanishing identically on $\{x_1=U=0\}$ gives $h\le 2$. Moreover, when $\delta=1$ in Theorem~3.4, evaluation of the homogeneous quintic product $F_2F_3$ on $\mathbb F_5^s$ remains injective (a homogeneous polynomial of degree $d=q$ vanishing throughout $\mathbb F_q^s$ is identically zero). The bound of at most $4$ exceptional parameters in Theorem~3.11 also suffices at $q=5$.}

\clearpage
\Needspace{6\baselineskip}
\Heading{References}
\small\raggedright

\entry{2.4}{\hypertarget{ref1}{[1]}}{E. Artin, \emph{The Collected Papers of Emil Artin}, S. Lang and J. T. Tate (eds.), Addison-Wesley, 1965.}

\entry{2.4}{\hypertarget{ref2}{[2]}}{J. Ax and S. Kochen, \emph{Diophantine problems over local fields. I}, Amer. J. Math. \textbf{87} (1965), 605--630.}

\entry{2.4}{\hypertarget{ref3}{[3]}}{B. J. Birch, D. J. Lewis, and T. G. Murphy, \emph{Simultaneous quadratic forms}, Amer. J. Math. \textbf{84} (1962), 110--115.}

\entry{2.4}{\hypertarget{ref4}{[4]}}{A. Cafure and G. Matera, \emph{Improved explicit estimates on the number of solutions of equations over a finite field}, Finite Fields Appl. \textbf{12} (2006), no. 2, 155--185.}

\entry{2.4}{\hypertarget{ref5}{[5]}}{V. B. Dem'yanov, \emph{On cubic forms in discretely normed fields}, Dokl. Akad. Nauk SSSR (N.S.) \textbf{74} (1950), 889--891.}

\entry{2.4}{\hypertarget{ref6}{[6]}}{V. B. Dem'yanov, \emph{Pairs of quadratic forms over a complete field with discrete norm with a finite field of residue classes}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{20} (1956), 307--324.}

\entry{2.4}{\hypertarget{ref7}{[7]}}{J. H. Dumke, \emph{Diophantine Equations in Many Variables}, Doctoral Dissertation, Georg-August-Universit\"at G\"ottingen, 2014. Public repository: \href{https://ediss.uni-goettingen.de/bitstream/11858/00-1735-0000-0023-992F-5/1/Diophantine\%20Equations\%20in\%20Many\%20Variables.pdf}{eDiss}.}

\entry{2.4}{\hypertarget{ref8}{[8]}}{H. Hasse, \emph{Darstellbarkeit von Zahlen durch quadratische Formen in einem beliebigen algebraischen Zahlk\"orper}, J. Reine Angew. Math. \textbf{153} (1924), 113--130.}

\entry{2.4}{\hypertarget{ref9}{[9]}}{H. Hasse, \emph{Zur Theorie der abstrakten elliptischen Funktionenk\"orper. III}, J. Reine Angew. Math. \textbf{175} (1936), 193--208.}

\entry{2.4}{\hypertarget{ref10}{[10]}}{S. Lang, \emph{Algebraic groups over finite fields}, Amer. J. Math. \textbf{78} (1956), 555--563.}

\entry{2.4}{\hypertarget{ref11}{[11]}}{D. J. Lewis, \emph{Cubic homogeneous polynomials over $p$-adic number fields}, Ann. of Math. (2) \textbf{56} (1952), 473--478.}

\entry{2.4}{\hypertarget{ref12}{[12]}}{D. J. Lewis and S. E. Schuur, \emph{Varieties of small degree over finite fields}, J. Reine Angew. Math. \textbf{262/263} (1973), 293--306. DOI: \href{https://doi.org/10.1515/crll.1973.262-263.293}{10.1515/crll.1973.262-263.293}.}

\entry{2.4}{\hypertarget{ref13}{[13]}}{W. M. Schmidt, \emph{Equations over Finite Fields: An Elementary Approach}, Lecture Notes in Mathematics, Vol. 536, Springer-Verlag, Berlin, 1976.}

\entry{2.4}{\hypertarget{ref14}{[14]}}{W. M. Schmidt, \emph{Simultaneous $p$-adic zeros of quadratic forms}, Monatsh. Math. \textbf{90} (1980), no. 1, 45--65.}

\entry{2.4}{\hypertarget{ref15}{[15]}}{T. A. Springer, \emph{Some properties of cubic forms over fields with a discrete valuation}, Nederl. Akad. Wetensch. Proc. Ser. A \textbf{58} = Indag. Math. \textbf{17} (1955), 512--516.}

\entry{2.4}{\hypertarget{ref16}{[16]}}{G. Terjanian, \emph{Un contre-exemple \`a une conjecture d'Artin}, C. R. Acad. Sci. Paris S\'er. A--B \textbf{262} (1966), A612.}

\entry{2.4}{\hypertarget{ref17}{[17]}}{E. Warning, \emph{Bemerkung zur vorstehenden Arbeit von Herrn Chevalley}, Abh. Math. Sem. Univ. Hamburg \textbf{11} (1935), 76--83.}

\entry{2.4}{\hypertarget{ref18}{[18]}}{A. Weil, \emph{Sur les courbes alg\'ebriques et les vari\'et\'es qui s'en d\'eduisent}, Hermann, Paris, 1948.}

\entry{2.4}{\hypertarget{ref19}{[19]}}{J. Zahid, \emph{Simultaneous zeros of a cubic and quadratic form}, arXiv:1001.1055v1 [math.NT], 2010; published in J. London Math. Soc. (2) \textbf{84} (2011), no. 3, 612--630, DOI: \href{https://doi.org/10.1112/jlms/jdr018}{10.1112/jlms/jdr018}.}

\entry{2.4}{\hypertarget{ref20}{[20]}}{J. Zahid, \emph{Zeros of $p$-adic forms}, J. Number Theory \textbf{129} (2009), 2439--2456, DOI: \href{https://doi.org/10.1016/j.jnt.2009.04.004}{10.1016/j.jnt.2009.04.004}.}

\entry{2.4}{\hypertarget{ref21}{[21]}}{Y. Pourchet, \emph{Formes cubiques sur les corps locaux}, S\'eminaire Delange-Pisot-Poitou. Th\'eorie des nombres \textbf{7} (1965--1966), no. 2, expos\'e no. 18, pp. 1--9. \href{https://www.numdam.org/item/SDPP\_1965-1966\_\_7\_2\_A6\_0/}{Numdam}.}

\par\normalfont\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. A Gemini 4 Neon agent developed the proof. GPT-6.3 Astra assisted with internal review. The result is supported by a written proof without a Lean formalization. This text was generated primarily by AI. Codex agents translated the manuscript into English. Review to date was internal. No independent human verification is claimed. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/quadratic-cubic-p-ge-5/tree/3e31f90d59bfeb649c6a36dfff128a43b8982c3f}{Public project materials, revision \texttt{3e31f90d59}.}\par\noindent\textbf{Related example.} The ternary cubic and auxiliary quartic in Remark~3.5 also appear in the \href{https://github.com/SatoriYoukai/lewis-schuur-f7/tree/b195c581ac4dab1a98214a33772b6b28fa8600b2}{companion note on the Lewis--Schuur endpoint}. Its \href{https://github.com/SatoriYoukai/lewis-schuur-f7/blob/b195c581ac4dab1a98214a33772b6b28fa8600b2/Seven.lean}{Lean checks} concern that example alone. The proof of Theorem~3.4 here is independent.\par\endgroup
\end{document}